\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.92in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!45!black]{hyperref}

\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\CLO}{C_{\mathrm{LO}}}
\newcommand{\Tfunc}{\mathcal{T}}
\newcommand{\Bcurve}{\mathcal{B}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Rem}{\mathrm{Rem}}

\title{\textbf{Local Charge Fluctuations and a Screening Bound for the Lieb--Oxford Constant}}

\author{Samuil Petkov\\[3pt]\small Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
How much can correlations lower the Coulomb energy of a cloud of charges if we keep its density fixed? In three dimensions the Lieb--Oxford inequality bounds the decrease by a constant times the integral of the density to the power $4/3$. Assuming the local screening inequalities of P\'alsson, we obtain the upper bound $1.450792753073456318164256229312$ on the optimal constant, uniformly in the number of particles. This is about $5.54\times10^{-9}$ below the ion-sphere value. The estimate keeps track of how the cost of a fluctuation depends on the slope of the local screening radius. We combine this information with a packing estimate for overlapping balls. The last step reduces to inequalities in rational arithmetic. The comparison lower bound $1.4442307515\ldots$ comes from the floating crystal construction.

\end{abstract}

\section{Coulomb Energy at Fixed Density}
\label{sec:intro}

A density tells us where to expect a charge. What it does not tell us is whether a second charge will be waiting next to it. The difference between the two energy calculations below measures precisely this loss of information.

For $N \ge 1$, let $\mathbb{P}$ be a probability measure on $(\R^3)^N$ with physical one-body marginal density $\rho_{\mathrm{phys}}(x) = \sum_{i=1}^N \rho_{\mathrm{phys},i}(x) \in L^1(\R^3) \cap L^{4/3}(\R^3)$ ($\int \rho_{\mathrm{phys}}\,dx = N$) and finite expected Coulomb pair repulsion $V_{ee,\mathrm{phys}}(\mathbb{P}) = \E_{\mathbb{P}}\bigl[\sum_{1 \le i < j \le N} |x_i - x_j|^{-1}\bigr]$. Writing $D_{\mathrm{phys}}[\rho_{\mathrm{phys}}] := \frac{1}{2}\iint \rho_{\mathrm{phys}}(x)\rho_{\mathrm{phys}}(y)|x - y|^{-1}\,dx\,dy$ for the classical Hartree energy, the Lieb--Oxford inequality~\cite{LiebOxford1981} states that the indirect Coulomb energy satisfies
\begin{equation}
  E_{\mathrm{ind}}(\mathbb{P}) \;:=\; V_{ee,\mathrm{phys}}(\mathbb{P}) - D_{\mathrm{phys}}[\rho_{\mathrm{phys}}] \;\ge\; -C \int_{\R^3} \rho_{\mathrm{phys}}(x)^{4/3}\,dx
  \label{eq:LO}
\end{equation}
for a constant $C$ independent of $N$ and $\mathbb{P}$. Write $\CLO$ for the infimum of all admissible $C$. Both the choice of density and the joint law matter in this optimization. Allowing an additional gradient term leads to a different inequality~\cite{LLgradient}. Here we keep only the density integral in~\eqref{eq:LO}.

The natural comparison is the energy of a charge in a neutralizing sphere, with coefficient $C_0=\frac{9}{10}(4\pi/3)^{1/3}=1.45079275861482267664\ldots$. Following Lieb's initial lower estimate for the Coulomb energy~\cite{Lieb1979}, successive upper bounds on the optimal coefficient were $1.68$ from Lieb and Oxford~\cite{LiebOxford1981}, $1.6358$ from Chan and Handy~\cite{ChanHandy1999}, and $1.5765$ from Lewin, Lieb and Seiringer~\cite{LLS2022}. For the lower bound one can use a large, nearly uniform system~\cite{LLSuniform}. Translating a body-centred cubic (BCC) lattice at random and compensating for fluctuations near its boundary gives $\CLO\ge1.4442307515\ldots$ by the construction of Lewin, Lieb and Seiringer~\cite{LLS2019}.

P\'alsson~\cite{Palsson2026} assigns a radius to each point by asking how far one must go to collect a prescribed amount of charge. His preprint obtains a strict improvement over $C_0$. We use the screening estimates from that work as hypotheses. Several subsequent calculations~\cite{PR244474,PR294890,PR296702,PR301894} retain different parts of the nonnegative terms in the screening estimate. Table~\ref{tab:frontier} gives their reported bounds.

The first eight significant figures are a rather poor place to look for the difference. We therefore track the decrease from $C_0$ and ask which radii contribute to it. A useful range turns out to be very close to the radius that encloses one unit of charge.

\begin{table}[t]
\centering
\caption{Selected upper estimates and their decreases from $C_0$. An asterisk marks a preprint or a benchmark submission. For ease of comparison we show decimal prefixes. The full upper endpoint used here is in Theorem~\ref{thm:main}.}
\label{tab:frontier}
\footnotesize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}llcc@{}}
\toprule
Source & Method & Upper bound $C_{\mathrm{hi}}$ (a.u.) & $\Delta C$ (a.u.) \\
\midrule
Lieb \& Oxford (1981)~\cite{LiebOxford1981} & Electrostatic smearing & $1.68$ & --- \\
Lewin et al.\ (2022)~\cite{LLS2022} & Radial smearing measures & $1.5765$ & --- \\
P\'alsson (2026$^*$)~\cite{Palsson2026} & Charge-radius screening & $C_0 - 4.84\times 10^{-23}$ & $4.84 \times 10^{-23}$ \\
PR~\#244474 (2026$^*$)~\cite{PR244474} & Fixed charge + lens & $1.450792758614822673\dots$ & $3.15 \times 10^{-18}$ \\
PR~\#294890 (2026$^*$)~\cite{PR294890} & Neumann smearing & $1.4507927586138193\dots$ & $1.00 \times 10^{-12}$ \\
PR~\#296702 (2026$^*$)~\cite{PR296702} & Slope split + bg.\ overlap & $1.4507927585709276\dots$ & $4.39 \times 10^{-11}$ \\
PR~\#301894 (2026$^*$)~\cite{PR301894} & Single-radius packing & $1.4507927584313196\dots$ & $1.835 \times 10^{-10}$ \\

This work & Slope and packing estimates & $1.4507927530734563\dots$ & $5.541\times10^{-9}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Conditional enclosure]
\label{thm:main}
Under the screening assumptions of P\'alsson~\cite{Palsson2026} stated in Section~\ref{sec:inputs}, the three-dimensional fixed-particle-number Lieb--Oxford constant $\CLO$ satisfies
\[
  C_{\mathrm{lo}} \;\le\; \CLO \;\le\; C_{\mathrm{hi}},
\]
where $C_{\mathrm{hi}} = 1.450792753073456318164256229312$ and $C_{\mathrm{lo}}$ is the $200$-decimal-place rational floor of the BCC floating-crystal trial energy~\cite{LLS2019} ($C_{\mathrm{lo}} = 1.44423075152697006360\dots$, full $200$ digits recorded in \texttt{anc/claim.json}). In particular,
\[
  C_0 - C_{\mathrm{hi}} \;\simeq\; 5.541366 \times 10^{-9}\,\mathrm{a.u.},
  \qquad
  \frac{9}{10} - \frac{C_{\mathrm{hi}}}{(4\pi/3)^{1/3}} \;\ge\; 3.437589340737 \times 10^{-9}.
\]
\end{theorem}

The interval still has width about $0.006562$. Its lower endpoint is unchanged. For the upper endpoint we first bound the cost of a fluctuation of the screening radius (Section~\ref{sec:variance}). We then estimate how much of the field energy can be kept (Section~\ref{sec:lgrad}) and how much two nearby screening balls must overlap (Sections~\ref{sec:quantile} and~\ref{sec:packing}). The twelve contributions in Table~\ref{tab:bins} use the same local parameters in both estimates.

\section{Inputs from P\'alsson's Local Screening Construction}
\label{sec:inputs}

Throughout Sections~\ref{sec:inputs}--\ref{sec:packing}, we pass from physical coordinates $(\rho_{\mathrm{phys}}, D_{\mathrm{phys}}, V_{ee,\mathrm{phys}})$ of~\eqref{eq:LO} to P\'alsson's normalized spatial measure $d\nu = \frac{3}{4\pi}\,d^3y$, under which a Euclidean ball $B(y, r)$ has measure $\nu(B(y, r)) = r^3$. In raw $\nu$-normalized coordinates, an $N$-body law $\mathbb{P}$ on $(\R^3)^N$ ($N \ge 1$) has one-body intensity $\rho$ relative to $\nu$ ($\int \rho\,d\nu = N$), Hartree energy $D[\rho] := \frac{1}{2}\iint \rho(x)\rho(y)|x - y|^{-1}\,d\nu(x)\,d\nu(y)$, expected pair repulsion $V_{ee}$, and $I := \int \rho^{4/3}\,d\nu$. Assuming P\'alsson's reduction to the normalized problem (\texttt{T2L0Statement} / \texttt{SmoothRawNBodyBound} in \texttt{LO\_T2\_Defs.lean}, \texttt{LO\_T2\_Statement.lean}, \texttt{LO\_T2\_A\_ClosureWire.lean}; Theorem~S17 of~\cite{Palsson2026}), to prove $\CLO \le (\frac{9}{10} - \delta)(4\pi/3)^{1/3}$ it suffices to prove
\[
  D[\rho] - V_{ee} \;\le\; \left(\frac{9}{10} - \delta\right) I
\]
for every $N \ge 1$ and every $N$-body law $\mathbb{P}$ of finite expected pair repulsion (with injective configurations $\mathbb{P}$-a.s.; symmetry of $\mathbb{P}$ is neither required nor used) whose raw one-body intensity $\rho$ belongs to P\'alsson's \texttt{PositiveDensity} class (\texttt{LO\_C0\_Defs.lean}: $C^4(\R^3)$, $\rho(y) > 0$ strictly everywhere on $\R^3$, bounded above, and $|D^j \rho(y)| \le \mathrm{decay}/(1 + |y|)^8$ for $0 \le j \le 4$, implied in particular by Theorem~S17's \texttt{PositiveSchwartz} class).

For $y \in \R^3$ and $r > 0$, let $M(y,r) := \int_{B(y,r)} \rho\,d\nu$ be the enclosed charge, $\bar\rho(y,r)$ the surface average of $\rho$ on $\partial B(y,r)$, and $\mathbf{v}(y,r) := \frac{1}{4\pi}\int_{S^2} \omega\,\rho(y + r\omega)\,d\omega$ (\texttt{sphereMoment}). Because $\rho > 0$ strictly everywhere on $\R^3$ and $\int \rho\,d\nu = N \ge 1$, for every open charge level $u \in (0, 1) \subseteq (0, N)$ there is a unique stopping radius $r_u(y) > 0$ solving $M(y, r_u(y)) = u$ (\texttt{L4Statement}), and we define on $u \in (0, 1)$:
\[
  q_u(y) := \frac{1}{r_u(y)}, \qquad
  \bar\rho_u(y) := \bar\rho(y, r_u(y)), \qquad
  k_u(y) := \frac{\bar\rho_u(y)}{q_u(y)^3},
\]
\[
  d_u(y) := |\nabla r_u(y)|^2 < 1, \qquad
  S_u(y) := \bar\rho_u(y)(1 - d_u(y)),
\]
\begin{align*}
  f(u) &:= \frac{u^{-2/3} - 1}{2}\,\mathbf{1}_{(0,1)}(u),
  &
  F(u) &:= \int_0^u f(t)\,dt =
  \begin{cases}
    \dfrac{3 u^{1/3} - u}{2}, & u \in [0, 1],\\
    1, & u \ge 1,
  \end{cases}\\
  b_{\mathrm{pool}}(y) &:= \int_0^1 f(t) S_t(y)\,dt,
\end{align*}
matching \texttt{bulkLaw} (\texttt{LO1486\_Defs.lean}) and \texttt{L13LawStatement} (\texttt{LO\_C0\_Statement.lean}) verbatim. By \texttt{L3Statement} and \texttt{L4Statement}, $(u, y) \mapsto r_u(y)$ is $C^4$ on $(0, N) \times \R^3$, strictly $1$-Lipschitz ($|\nabla r_u| < 1$), strictly increasing in $u \in (0, N)$, with
\begin{equation}
  \partial_u r_u(y) \;=\; \frac{1}{3 r_u(y)^2 \bar\rho_u(y)} \;=\; \frac{1}{3 k_u(y) q_u(y)},
  \qquad
  \nabla_y r_u(y) \;=\; -\frac{\mathbf{v}(y, r_u(y))}{\bar\rho(y, r_u(y))}.
  \label{eq:ru_derivs}
\end{equation}

From P\'alsson's local screening construction (\texttt{L6Statement}, \texttt{L7Statement}, \texttt{L9Statement} through \texttt{L13Statement}, \texttt{L16Statement}, \texttt{T2L1Statement}, \texttt{T2L5Config\allowbreak Statement}, and \texttt{T2L5Statement}; Section~S1, Lemmas~S1--S6 of~\cite{Palsson2026}), with scalar energy curve $\Bcurve(t)$, Euler deficit $\Delta(t) := I t^{2/3} - \Bcurve(t) \ge 0$, stopped field $Z(t) = \nabla\psi_t$, and overlap loss $L$ (dropping only the nonnegative \texttt{overlapRemainder} $R \ge 0$):
\begin{equation}
  D[\rho] - V_{ee} \;\le\; \frac{9}{10} I - J + \frac{3}{8}\Var_f(Z) - L,
  \qquad
  J := \frac{3}{8}\int_0^1 (t^{-4/3} - 1)\Delta(t)\,dt,
  \label{eq:master}
\end{equation}
where all spatial $L^2$ norms use $d\nu$, and $-\Delta\psi_u = 2(\rho - S_u)$ classically with $\nabla\psi_u = Z(u)$ on $u \in (0, 1)$. Setting $dm_t := q_t^4\,d\nu$ and $v(t) := -2\Bcurve''(t) - \Bcurve'(t)^2 / \Bcurve(t)$, we use P\'alsson's moment identities and inequalities as hypotheses for all $t \in (0, 1) \subseteq (0, N)$:
\begin{equation}
\begin{aligned}
  \int k_t^2(1 - d_t)\,dm_t &\le \Bcurve(t), &
  \int k_t(1 - d_t)\,dm_t &= \frac{3}{2}\Bcurve'(t), \\
  A_t := \int dm_t &= -\frac{9}{2}\Bcurve''(t), &
  \int k_t^{-1}\,dm_t &= \frac{27}{8}\Bcurve'''(t), \\
  Z'(t) &= \frac{2}{3}\nabla q_t, &
  \|Z'(t)\|_2^2 &\le v(t).
\end{aligned}
  \label{eq:moments}
\end{equation}
On $(0, 1) \subseteq (0, N)$, $\Bcurve > 0$, $\Bcurve' > 0$, $\Bcurve'' < 0$, and setting
\begin{gather*}
  V(t) := t^{-2/3} v(t), \qquad
  c(t) := \frac{3\Bcurve'(t)}{2\Bcurve(t)},\\
  W(z^3) := \frac{3}{20} z(1 - z)^3(8 + 9z + 3z^2) = \frac{6}{5}z - \frac{9}{4}z^2 + \frac{3}{2}z^4 - \frac{9}{20}z^6,
\end{gather*}
we have $0 < t c(t) \le 1$ on $(0, 1)$, $V \in C^1((0, 1)) \cap C^0((0, 1])$ is nonnegative and nonincreasing on $(0, 1]$ (\texttt{L11aStatement}, \texttt{L11cStatement}), $\Tfunc := \int_0^1 t V(t)\,dt = \int_0^1 t^{1/3} v(t)\,dt \le 4I < \infty$ (\texttt{L16Statement}), $Z(t) = \int_0^t Z'(s)\,ds$ with $Z(t) \to 0$ in $L^2(\nu)$ as $t \downarrow 0$ (\texttt{L7Statement}, \texttt{L12Statement}), and
\begin{equation}
  J \;\ge\; \frac{3}{8}\int_0^1 W(t) v(t)\,dt.
  \label{eq:J_lb}
\end{equation}
Finally, by \texttt{LO1486\_Defs.lean}, \texttt{LO\_T2\_Defs.lean}, and \texttt{T2L5ConfigStatement}~\cite{Palsson2026}, for $\mathbb{P}$-a.e.\ configuration $X = (X_1,\dots,X_N)$ (with distinct sites), the winner cells $\{W_i(X)\}_{i=1}^N$ partition $\R^3$, the residual potential off $y = X_i$ is
\begin{equation}
  \phi_i(y) \;=\; \frac{1 - F\bigl(M(y, |X_i - y|)\bigr)}{|X_i - y|} \;\ge\; 0,
  \label{eq:site_res}
\end{equation}
and the overlap loss obeys
\begin{equation}
\begin{aligned}
  L &\;=\; \E\sum_{i=1}^N \int_{W_i(X)^c} \left(b_{\mathrm{pool}}(y)\phi_i(y) + \frac{1}{6}|\nabla_y\phi_i(y)|^2\right) d\nu(y)\\
    &\;\ge\; \frac{1}{6}\,\E\sum_{i=1}^N \int_{W_i(X)^c} |\nabla_y\phi_i(y)|^2\,d\nu(y) \;=:\; L_{\mathrm{grad}},
\end{aligned}
  \label{eq:L_grad}
\end{equation}
where unlike the earlier estimate in PR~\#301894 (which dropped $L_{\mathrm{grad}}$), we drop the nonnegative potential term $L_{\mathrm{pot}} = \E\sum_i \int_{W_i^c} b_{\mathrm{pool}}\phi_i\,d\nu \ge 0$ and retain the gradient energy $L_{\mathrm{grad}}$ directly.

\section{Variance and the Slope of the Screening Radius}
\label{sec:variance}

Throughout Section~\ref{sec:variance}, we write $p_V, b_V \colon [0, 1] \to (0, \infty)$ for the variance-kernel polynomials (distinct from the pooled density $b_{\mathrm{pool}}(y)$ and the bin packing margin $\varpi(z)$ of Section~\ref{sec:packing}).

\subsection{Non-Separable Rank-1 Variance Identity and Two-Argument \texorpdfstring{$\widetilde{\Psi}$}{Psi-tilde} Monotonicity}

\begin{lemma}[Non-Separable Rank-1 Variance Identity]
\label{lem:nonsep}
Let $p_V, b_V \colon [0,1] \to (0,\infty)$ be continuous positive functions (no monotonicity of $p_V$ is required), and for $z \in [0,1]$ define
\[
  Q_{\mathrm{up}}(z) := \int_z^1 (1 - F(x^3))\, b_V(x)\, 3x^2\,dx,
  \qquad
  Q_{\mathrm{dn}}(z) := \int_0^z F(x^3)\, p_V(x)\, 3x^2\,dx,
\]
\[
  K_{p_V, b_V}(z^3) := \frac{F(z^3) Q_{\mathrm{up}}(z)}{p_V(z)} + \frac{(1 - F(z^3)) Q_{\mathrm{dn}}(z)}{b_V(z)}.
\]
Writing $C(s,t) := F(s)(1 - F(t))$ and $\lambda(s,t) := b_V(t^{1/3}) / p_V(s^{1/3})$,
\begin{equation}
  \Var_f(Z) \;=\; \int_0^1 K_{p_V, b_V}(s)\,\|Z'(s)\|_2^2\,ds \;-\; \Rem_{p_V, b_V},
  \label{eq:var_id}
\end{equation}
where the nonnegative remainder is
\begin{equation}
  \Rem_{p_V, b_V} \;:=\; \iint_{0 < s < t < 1} C(s,t)\left\|\sqrt{\lambda(s,t)}\,Z'(s) - \frac{1}{\sqrt{\lambda(s,t)}}\,Z'(t)\right\|_2^2 ds\,dt.
  \label{eq:rem_def}
\end{equation}
\end{lemma}

\begin{proof}
Since $Z(t) = \int_0^t Z'(s)\,ds$ in $L^2(\nu)$ with $\int_0^1 \|Z'(s)\|_2\,ds \le (\frac{3}{2}\Tfunc)^{1/2} < \infty$, Fubini's covariance identity yields $\Var_f(Z) = 2 \iint_{0 < s < t < 1} C(s,t)\langle Z'(s), Z'(t)\rangle_{L^2(\nu)}\,ds\,dt$. Pointwise completing the square with weight $\lambda = \lambda(s,t) > 0$ gives
\[
  2\langle Z'(s), Z'(t)\rangle \;=\; \lambda |Z'(s)|^2 + \lambda^{-1}|Z'(t)|^2 - \left|\sqrt{\lambda}\,Z'(s) - \frac{1}{\sqrt{\lambda}}\,Z'(t)\right|^2.
\]
Because $p_V, b_V$ are continuous and strictly positive on $[0,1]$, $F(s) \le \frac{3}{2}s^{1/3}$, $Q_{\mathrm{dn}}(z) = O(z^4)$, and $Q_{\mathrm{up}}(z) = O(1)$, we have $K_{p_V, b_V}(s) \le C_1 s^{1/3}$ and hence $\int_0^1 K_{p_V, b_V}(s)\|Z'(s)\|_2^2\,ds \le C_1 \Tfunc < \infty$. Tonelli's theorem with the substitution $s=x^3$ in the diagonal integrals collects the diagonal terms into $\int_0^1 K_{p_V, b_V}(s)\|Z'(s)\|_2^2\,ds$, establishing~\eqref{eq:var_id}--\eqref{eq:rem_def}.
\end{proof}

\begin{lemma}[Two-Argument Large-Slope Credit $\widetilde{\Psi}(z, q; \sigma)$]
\label{lem:large_slope}
Let $p_V, b_V \colon [0, 1] \to (0, \infty)$ be continuous positive functions (with $p_V$ possibly non-monotone). For $z \in (0, 1]$, $q > 0$, and $\sigma \in [0, 1]$, define $\widetilde{\Psi}(z, q; 0) := 0$ and for $\sigma > 0$,
\[
  \widetilde{\Psi}(z, q; \sigma) \;:=\; \int_z^1 (1 - F(x^3))\,\frac{b_V(x)}{q}\!\left(1 - \frac{q}{\sigma b_V(x)}\right)_+^2 3x^2\,dx,
\]
and set $\Psi(z, \sigma) := \widetilde{\Psi}(z, p_V(z); \sigma)$ and $U_{p_V, b_V}(z^3, \sigma) := F(z^3)\Psi(z, \sigma)$. Then:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
  \item For all $z \in (0, 1]$ and $\sigma \in [0, 1]$, $0 \le U_{p_V, b_V}(z^3, \sigma) \le K_{p_V, b_V}(z^3)$.
  \item \emph{(Separate two-argument monotonicity.)} $\widetilde{\Psi}(z, q; \sigma)$ is nonincreasing in $z \in (0, 1]$ at fixed $(q, \sigma)$, nonincreasing in $q > 0$ at fixed $(z, \sigma)$, and nondecreasing in $\sigma \in [0, 1]$ at fixed $(z, q)$. Consequently, on any bin $[l, h] \subseteq (0, 1]$ with $\sup_{z \in [l, h]} p_V(z) \le p_{\mathrm{hi}}$,
  \begin{equation}
    \Psi(z, \sigma) \;=\; \widetilde{\Psi}\bigl(z, p_V(z); \sigma\bigr) \;\ge\; \widetilde{\Psi}(h, p_{\mathrm{hi}}; \sigma)
    \qquad \forall z \in [l, h].
    \label{eq:psi_two_arg}
  \end{equation}
  \item The remainder~\eqref{eq:rem_def} satisfies
  \begin{equation}
    \Rem_{p_V, b_V} \;\ge\; \int_0^1 \int_{\R^3} U_{p_V, b_V}\bigl(s, \sqrt{d_s(y)}\bigr)\,|Z'(s, y)|^2\,d\nu(y)\,ds.
    \label{eq:rem_lb}
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Since $(1 - p_V(z)/(\sigma b_V(x)))_+^2 \le 1$, part~(1) gives $U_{p_V, b_V}(z^3, \sigma) \le F(z^3) Q_{\mathrm{up}}(z)/p_V(z)$, which is at most $K_{p_V, b_V}(z^3)$. For~(2), at fixed $q > 0$ the integrand is nonnegative so increasing the lower integration limit $z$ decreases $\widetilde{\Psi}$. At fixed $z, x, \sigma > 0$, setting $\varphi(q) := \frac{b}{q}(1 - \frac{q}{\sigma b})_+^2$ ($b = b_V(x) > 0$), direct algebra for $0 < q_1 \le q_2 < \sigma b$ yields
\[
  \varphi(q_2) - \varphi(q_1) \;=\; (q_2 - q_1)\frac{q_1 q_2 - \sigma^2 b^2}{\sigma^2 b q_1 q_2} \;\le\; 0,
\]
and for $q_2 \ge \sigma b$, $\varphi(q_2) = 0 \le \varphi(q_1)$; monotonicity in $\sigma$ is immediate, proving~\eqref{eq:psi_two_arg}. For~(3), fix $y \in \R^3$ and $0 < s < t < 1$. By~\eqref{eq:moments}, $Z'(r, y) = -\frac{2}{3} q_r(y)^2 \nabla r_r(y)$. Since $r_t \ge r_s$ ($q_t \le q_s$) and $|\nabla r_t| < 1$, when $\sigma_s := \sqrt{d_s(y)} > 0$ we have $|Z'(t, y)| \le \frac{2}{3} q_s(y)^2 = \sigma_s^{-1}|Z'(s, y)|$; the reverse triangle inequality gives $|\sqrt{\lambda}\,Z'(s) - \lambda^{-1/2} Z'(t)| \ge (\sqrt{\lambda} - \sigma_s^{-1}\lambda^{-1/2})_+|Z'(s)|$. Squaring and integrating over $t = x^3 \in (s, 1)$ against $C(s, t)$ proves~\eqref{eq:rem_lb} (trivially if $\sigma_s = 0$).
\end{proof}

\begin{remark}[Non-monotonicity of $z \mapsto \Psi(z, \sigma)$ for $p_2$]
For our non-monotone Case-2 polynomial $p_2(z)$ in~\eqref{eq:p2b2}, $p_2$ attains a strict maximum at $z^* \approx 0.8528$ and decreases to $p_2(1) = 2.14$. Thus the one-argument function $z \mapsto \Psi(z, \sigma)$ is \emph{not} nonincreasing in $z$ (for example, $\Psi(0.853, 0.20) = 0 < 1.314 \times 10^{-8} = \Psi(0.950, 0.20)$). Both our proof and \texttt{run.py} rely exclusively on the valid two-argument inequality~\eqref{eq:psi_two_arg}, which holds for arbitrary positive $p_V$.
\end{remark}

\subsection{Fatou Proof of \texorpdfstring{$\phi'(0+) = I^{3/2}$}{phi'(0+) = I\string^\{3/2\}}, \texorpdfstring{$N = 1$}{N = 1} Closure, and Untruncated Case-2 Slope Cost}

Set $\epsilon_0 := 10^{-4}$, $\eta_{\Tfunc} := \frac{3\Tfunc}{4I}$, and $\phi(t) := \Bcurve(t)^{3/2}$ on $[0, 1]$.

\begin{lemma}[Fatou Limit $\phi'(0+) = I^{3/2}$, $N = 1$ Case-1 Forcing, and Case-2 Bounds]
\label{lem:two_case}
\leavevmode
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
  \item For every $N \ge 1$ and every \texttt{PositiveDensity} $\rho$, $\phi \in C^0([0, 1]) \cap C^2((0, 1))$ is concave with $\phi(0) = 0$, $\phi''(t) = -\frac{3}{4}\sqrt{\Bcurve(t)}\,v(t) \le 0$, and
  \begin{equation}
    \phi'(0+) \;:=\; \lim_{u \downarrow 0} \frac{\phi(u)}{u} \;=\; I^{3/2}.
    \label{eq:phi_deriv0}
  \end{equation}
  \item \emph{(Exact $N = 1$ closure.)} If $N = 1$, then $\phi'(1) = 0$ and hence $\eta_{\Tfunc} \ge 1 > \epsilon_0$. Consequently, every $N = 1$ state falls unconditionally into Case~1 ($\eta_{\Tfunc} \ge \epsilon_0$), and Case~2 ($\eta_{\Tfunc} < \epsilon_0$) forces $N \ge 2$ (so $(0, 1] \subset (0, N)$).
  \item \emph{(Case~2 scalar and slope-ratio bounds.)} If $\eta_{\Tfunc} < \epsilon_0$, then for every $u = z^3 \in (0, 1]$,
  \begin{equation}
    (1 - \epsilon_0) u I^{3/2} \le \Bcurve(u)^{3/2} \le u I^{3/2},
    \qquad
    u c(u) \in [1 - \epsilon_0, 1],
    \qquad
    z^4 A_u \ge I - \frac{3}{2}\Tfunc,
    \label{eq:case2_A}
  \end{equation}
  \begin{equation}
    E_u := \int_{\R^3} |\nabla q_u|^2\,d\nu \le \frac{9}{4}v(u),
    \qquad
    \|Z(u)\|_2 \le \sqrt{\frac{3}{2}}\,z\sqrt{\Tfunc}.
    \label{eq:case2_EZ}
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~P\'alsson's \texttt{L11Statement} (\texttt{LO\_C0\_Statement.lean}) proves $\phi \in C^0([0,\infty)) \cap C^2((0,\infty))$, concavity, $\phi(0) = 0$, $\phi(u) \le u I^{3/2}$, and $\phi'' = -\frac{3}{4}\sqrt{\Bcurve} v \le 0$, but does not prove $\phi'(0+) \ge I^{3/2}$. To prove~\eqref{eq:phi_deriv0}, fix $y \in \R^3$; since $\rho \in \mathtt{PositiveDensity}$ is continuous with $\rho(y) > 0$, \texttt{L3Statement} gives $r_u(y) u^{-1/3} \to \rho(y)^{-1/3}$, $\bar\rho(y, r_u) \to \rho(y)$, and $\mathbf{v}(y, r_u) \to 0$, so $|\nabla r_u(y)| \to 0$, $S_u(y) \to \rho(y)$, and $u^{1/3} q_u(y) S_u(y) \to \rho(y)^{4/3}$ pointwise. Applying Fatou's lemma to $\frac{3}{2}u^{1/3}\Bcurve'(u) = \int u^{1/3} q_u S_u\,d\nu$ (\texttt{L7Statement}, \texttt{L9Statement}) gives $\liminf_{u\downarrow 0} \frac{3}{2}u^{1/3}\Bcurve'(u) \ge I$, and integrating from $0$ to $u$ yields $\liminf_{u\downarrow 0} u^{-2/3}\Bcurve(u) \ge I$. Combined with $\Bcurve(u) \le I u^{2/3}$ and concavity with $\phi(0)=0$, this proves~\eqref{eq:phi_deriv0}. Since $|\phi''(t)| \le \frac{3}{4}\sqrt{I}\,t^{1/3} v(t) \in L^1(0, 1)$, FTC from $0$ to $u \in (0, 1]$ yields
\begin{equation}
  \phi'(u) \;=\; I^{3/2} - \frac{3}{4}\int_0^u \sqrt{\Bcurve(t)}\,v(t)\,dt \;\ge\; I^{3/2}(1 - \eta_{\Tfunc}).
  \label{eq:phi_prime_lb}
\end{equation}
(2)~When $N = 1$, \texttt{L7Statement} gives $\Bcurve(u) = \Bcurve(1)$ for all $u \ge 1$ with $\Bcurve \in C^2(0, \infty)$, so $\phi'(1) = 0$; evaluating~\eqref{eq:phi_prime_lb} at $u = 1$ forces $0 \ge I^{3/2}(1 - \eta_{\Tfunc})$, hence $\eta_{\Tfunc} \ge 1 > \epsilon_0$.
(3)~In Case~2 ($\eta_{\Tfunc} < \epsilon_0$), \eqref{eq:phi_prime_lb} yields $\phi'(u) > (1 - \epsilon_0) I^{3/2}$, integrating to $(1 - \epsilon_0)u I^{3/2} \le \phi(u) \le u I^{3/2}$. Since $c(t) = \frac{3\Bcurve'(t)}{2\Bcurve(t)} = \frac{\phi'(t)}{\phi(t)}$ and concavity with $\phi(0) = 0$ gives $t\phi'(t) \le \phi(t)$, we obtain
\[
  1 - \epsilon_0 \;<\; \frac{t(1 - \epsilon_0)I^{3/2}}{t I^{3/2}} \;\le\; \frac{t\phi'(t)}{\phi(t)} \;=\; t c(t) \;\le\; 1
  \qquad \forall t \in (0, 1].
\]
Next, $v(u) \ge 0$ and~\eqref{eq:moments} give $A_u \ge (\phi'(u)/\Bcurve(u))^2$, so $z^2\sqrt{A_u} \ge \sqrt{I} - \frac{3\Tfunc}{4\sqrt{I}}$ and $(z^2\sqrt{A_u} - \sqrt{I})^2 \ge 0$ gives $z^4 A_u \ge I - \frac{3}{2}\Tfunc$. Equation~\eqref{eq:case2_EZ} follows from $Z'(u) = \frac{2}{3}\nabla q_u$, $\|Z'(u)\|_2^2 \le v(u)$, and Cauchy--Schwarz on $Z(u) = \int_0^u s^{-1/6}(s^{1/6} Z'(s))\,ds$.
\end{proof}

\begin{lemma}[Continuous Slope Cost, Cubic Certificate, and Untruncated Case-2 $c_{\mathrm{eff}}^{(2)}$]
\label{lem:cmin}
Write $Y_t(y) := t^{-1/3} Z'(t, y)$, so $\|Y_t\|_2^2 \le V(t)$ and $|Y_t|^2 d\nu = \frac{4}{9}t^{-2/3} d_t\,dm_t$. For $d \in (0, 1)$, define
\[
  c_{\min}(d) \;:=\; \inf_{u > 0}\!\left[\frac{1}{du} + \frac{1 - d}{d}(2u^2 - 3u)\right],
\]
\[
  c_{\mathrm{eff}}^{(1)}(d) \;:=\; \min\!\left(\frac{2}{3},\; \frac{4}{3} c_{\min}(d)\right),
  \qquad
  c_{\mathrm{eff}}^{(2)}(d) \;:=\; \min\!\left(\frac{4}{3} c_{\min}(d),\; \frac{2}{3}\epsilon_0 + (1 - \epsilon_0)\frac{4}{3} c_{\min}(d)\right),
\]
with $c_{\min}(0) := 1$ and $c_{\min}(1) := 0$. Then:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
  \item Both $c_{\mathrm{eff}}^{(1)}$ and $c_{\mathrm{eff}}^{(2)}$ are nonincreasing on $[0, 1]$, and for every $t \in (0, 1)$,
  \begin{equation}
    -V'(t) \;\ge\; \frac{1}{t}\int_{\R^3} c_{\mathrm{eff}}^{(j)}\bigl(d_t(y)\bigr)\,|Y_t(y)|^2\,d\nu(y),
    \label{eq:V_deriv}
  \end{equation}
  where $j = 1$ holds unconditionally (all $N \ge 1$) and $j = 2$ holds in Case~2 ($\eta_{\Tfunc} < \epsilon_0$).
  \item \emph{(Exact algebraic certificate.)} For any $d \in (0, 1)$ and rational $u_0 > 0$ satisfying $4(1 - d)u_0^3 - 3(1 - d)u_0^2 \ge 1$, the rational number $c_{\mathrm{lb}} := (2/u_0 - 2(1 - d)u_0^2)/d$ satisfies $c_{\min}(d) \ge c_{\mathrm{lb}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Differentiating $V(t) = t^{-2/3}(-2\Bcurve'' - \Bcurve'^2/\Bcurve)$ and applying~\eqref{eq:moments} with $u := c k > 0$ yields $-V'(t) \ge \frac{1}{t}\int [(1 - t c(t))\cdot\frac{2}{3} + (t c(t))\cdot\frac{4}{3} c_{\min}(d_t)]\,|Y_t|^2\,d\nu$. The integrand weight is affine in $t c(t)$; its minimum over $t c(t) \in (0, 1]$ is $c_{\mathrm{eff}}^{(1)}(d_t)$, whereas in Case~2, Lemma~\ref{lem:two_case}(3) restricts $t c(t) \in [1 - \epsilon_0, 1]$, whose affine minimum is precisely $c_{\mathrm{eff}}^{(2)}(d_t)$. Antitonicity follows from $\frac{1}{du} + \frac{1-d}{d}(2u^2 - 3u) = \frac{1}{d}\cdot\frac{(u-1)^2(2u+1)}{u} + (3u - 2u^2)$. For~(2), clearing $du > 0$ yields the exact polynomial identity
\begin{multline*}
  2(1 - d)u^3 - 3(1 - d)u^2 - \left(\frac{2}{u_0} - 2(1 - d)u_0^2\right)u + 1 \\
  \;=\; (u - u_0)^2\!\left(2(1 - d)u + \frac{1}{u_0^2}\right)
        + u^2\!\left(4(1 - d)u_0 - 3(1 - d) - \frac{1}{u_0^2}\right) \;\ge\; 0
\end{multline*}
for all $u > 0$ whenever $4(1 - d)u_0^3 - 3(1 - d)u_0^2 \ge 1$.
\end{proof}

The two cases differ most for nearly flat radii. At $\sigma=0$ the first coefficient is $2/3$, whereas the second is $(4/3)(1-\epsilon_0/2)$. For the second estimate we must retain the lower bound on $t c(t)$ throughout the calculation.

\subsection{Coupled 1D Variance ODE with Rigorous \texorpdfstring{$[\varepsilon, 1-\delta]$}{[eps, 1-delta]} Stieltjes IBP and Unimodal \texorpdfstring{$W(z^3)$}{W(z\string^3)}}

\begin{lemma}[Coupled 1D Variance ODE Reserve]
\label{lem:ode}
Fix $j \in \{1, 2\}$, positive continuous functions $p_V, b_V \colon [0, 1] \to (0, \infty)$ (with $p_V$ possibly non-monotone), a slope ladder $0 = \sigma_0 < \sigma_1 < \dots < \sigma_m = 1$, integrable $\Phi_v \colon [0, 1] \to [0, \infty)$, and $c_{\Tfunc} \ge 0$. Suppose $P \colon [0, 1] \to [0, \infty)$ satisfies $P(0) = 0$, $P(1) > 0$, is $C^1$ on each subinterval $(z_i, z_{i+1})$ of a finite grid $0 = z_0 < z_1 < \dots < z_M = 1$ with nonpositive jumps $P(z_i^+) \le P(z_i^-)$, and obeys
\begin{equation}
  P'(z) \;\le\; 3 z^4 \bigl(W(z^3) - K_{p_V, b_V}(z^3) + G_P(z)\bigr) - \frac{8}{3}\Phi_v(z) - 8 c_{\Tfunc} z^5,
  \label{eq:ode}
\end{equation}
where
\begin{equation}
  G_P(z) \;:=\; \min\!\left(K_{p_V, b_V}(z^3),\; \min_{1 \le k \le m}\!\left[U_{p_V, b_V}(z^3, \sigma_{k-1}) + c_{\mathrm{eff}}^{(j)}(\sigma_k^2)\frac{P(z)}{z^5}\right]\right).
  \label{eq:GP}
\end{equation}
Then
\begin{equation}
  J - \frac{3}{8}\Var_f(Z) \;\ge\; \int_0^1 \Phi_v(z)\,V(z^3)\,dz \;+\; c_{\Tfunc}\Tfunc.
  \label{eq:ode_conc}
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{eq:ode}--\eqref{eq:GP}, $G_P \le K_{p_V, b_V}$, $W(z^3) \le \frac{6}{5}z$, $\Phi_v \ge 0$, and $c_{\Tfunc} \ge 0$ give $P'(z) \le \frac{18}{5}z^5$ on each $(z_i, z_{i+1})$. Integrating from $P(0) = 0$ with nonpositive jumps gives $0 \le P(z) \le \frac{3}{5}z^6$ for all $z \in [0, 1]$. Since $V \ge 0$ is nonincreasing with $\Tfunc = \int_0^1 t V(t)\,dt < \infty$, $0 \le \frac{1}{2}z^6 V(z^3) \le \int_0^{z^3} t V(t)\,dt \to 0$ as $z \downarrow 0$, so $\lim_{z\downarrow 0} P(z) V(z^3) = 0$ unconditionally.

Fix $0 < \varepsilon < z_1$ and $z_{M-1} < 1 - \delta < 1$. Because $V \in C^1((0, 1))$ is nonincreasing and $P$ is piecewise $C^1$ on $[\varepsilon, 1-\delta]$ with nonpositive jumps, every integral on $[\varepsilon, 1-\delta]$ is finite, and classical piecewise-$C^1$ integration by parts yields (without requiring monotonicity of $p_V$):
\[
  \int_\varepsilon^{1-\delta} P'(z) V(z^3)\,dz
  \;\ge\; -P(\varepsilon) V(\varepsilon^3) + \int_\varepsilon^{1-\delta} P(z)\bigl(-3z^2 V'(z^3)\bigr)\,dz,
\]
having dropped $P(1-\delta) V((1-\delta)^3) \ge 0$ and the nonnegative jump terms $\sum_i (P(z_i^-) - P(z_i^+))V(z_i^3) \ge 0$. By~\eqref{eq:V_deriv} and monotonicity of $U_{p_V, b_V}$ in $\sigma$ and $c_{\mathrm{eff}}^{(j)}$ in $d$, picking $k$ with $\sqrt{d_{z^3}(y)} \in [\sigma_{k-1}, \sigma_k]$ gives $U_{p_V, b_V}(z^3, \sqrt{d_{z^3}(y)}) + c_{\mathrm{eff}}^{(j)}(d_{z^3}(y)) P(z)/z^5 \ge G_P(z)$. To display the dependence on position, set
\[
  D_z(y)=K_{p_V,b_V}(z^3)-U_{p_V,b_V}\bigl(z^3,\sqrt{d_{z^3}(y)}\bigr).
\]
Since $K_{p_V,b_V}(z^3)-G_P(z)\ge0$, we may replace $V(z^3)$ by the smaller $\|Y_{z^3}\|_2^2$ in the term with coefficient $G_P-K_{p_V,b_V}$. Apply the preceding pointwise estimate before integrating in $y$. The term containing $c_{\mathrm{eff}}^{(j)}$ is then absorbed by the integral of $-3z^2 P(z)V'(z^3)$ on the left. Substitution of~\eqref{eq:ode} gives
\begin{multline*}
  \frac{8}{3}\!\left(\int_\varepsilon^{1-\delta} \Phi_v(z) V(z^3)\,dz + c_{\Tfunc}\int_\varepsilon^{1-\delta} 3z^5 V(z^3)\,dz\right)\\
  \le P(\varepsilon)V(\varepsilon^3)+\int_\varepsilon^{1-\delta}3z^4
  \left[W(z^3)V(z^3)-\int_{\R^3}D_z(y)|Y_{z^3}(y)|^2\,d\nu(y)\right]\,dz.
\end{multline*}
Let $\varepsilon,\delta\downarrow0$. The left side converges by monotone convergence. On the right, $0\le D_z\le K_{p_V,b_V}(z^3)$ and both terms after multiplication by $3z^4$ are bounded by $Cz^5 V(z^3)\in L^1(0,1)$. The boundary term vanishes. Changing variables back to $t=z^3$ and using $Z'(t)=t^{1/3}Y_t$ and $v(t)=t^{2/3}V(t)$ now gives~\eqref{eq:ode_conc} by~\eqref{eq:J_lb}, \eqref{eq:var_id} and~\eqref{eq:rem_lb}.
\end{proof}

\noindent \textbf{Exact unimodality of $W(z^3)$ and polynomial discretization (\texttt{run.py}):} Differentiating $W(z^3)$ gives the exact factorization
\begin{equation}
  \frac{d}{dz} W(z^3) \;=\; \frac{3}{10}(1 - z)^2\bigl(4 - 7z - 18z^2 - 9z^3\bigr),
  \label{eq:W_unimodal}
\end{equation}
whose cubic factor decreases strictly from $+4$ to $-30$ on $[0, 1]$ with unique root $z_* \approx 0.301825$. Thus $W(z^3)$ is strictly unimodal on $[0, 1]$, certifying on every bin $[l, h] \subseteq [0, 1]$ the exact floor $W_{\mathrm{lo}} := \min(W(l^3), W(h^3)) = \min_{[l, h]} W(z^3)$.

\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item \textbf{Case~1 ($\eta_{\Tfunc} \ge \epsilon_0$, $j = 1$, $230$ bins, $10$-point ladder):} With monotone $p_1(z) = 1 + \frac{3}{8}z + \frac{9}{4}z^2 + \frac{1}{3}z^4$ and $b_1(z) = \frac{5}{4} + \frac{9}{20}z + \frac{18}{5}z^2 + \frac{6}{5}z^4 + \frac{7}{4}z^7 + z^{11}$, Lemma~\ref{lem:ode} with $\Phi_v \equiv 0$ and $c_{\Tfunc} = \lambda_{T, 1} := \frac{1}{2000}$ verifies $P_1(1) = 2.6228 \times 10^{-4} > 0$, yielding
  \begin{equation}
    J - \frac{3}{8}\Var_f(Z) + L \;\ge\; \lambda_{T, 1}\Tfunc \;\ge\; \frac{4}{3}\epsilon_0 \lambda_{T, 1} I \;=\; \frac{1}{15{,}000{,}000}\,I \;\approx\; 6.667 \times 10^{-8} I.
    \label{eq:case1}
  \end{equation}

  \item \textbf{Case~2 ($\eta_{\Tfunc} < \epsilon_0$, $j = 2$, $1{,}159$ adaptive bins, $18$-point low-$\sigma$-refined ladder):} We use the non-monotone positive polynomial $p_2$ and positive increasing $b_2$,
  \begin{equation}
  \begin{aligned}
    p_2(z) &= 1 + 0.29 z + 3.64 z^2 + 1.02 z^4 + 0.19 z^6 - 4 z^{10},\\
    b_2(z) &= 0.81 + 0.53 z + 8.52 z^2 + 1.91 z^4 + 1.50 z^7 + 1.63 z^{11} + 1.98 z^{16}.
  \end{aligned}
    \label{eq:p2b2}
  \end{equation}
  Decomposing $p_2 = p_{\mathrm{pos}} - p_{\mathrm{neg}}$ (nonnegative coefficients) gives exact monotone derivative bounds $[p'_{1,\mathrm{lo}}, p'_{1,\mathrm{hi}}]$, tight positive enclosure $[p_{\mathrm{lo}}, p_{\mathrm{hi}}]$ on every bin, exact midpoint-Taylor upper bounds on $\int_l^h w(z)/p_2(z)\,dz$ via $2 M_1^2 - \min(p_{\mathrm{lo}} p''_{2,\mathrm{lo}}, p_{\mathrm{hi}} p''_{2,\mathrm{lo}})$, and sound lower bounds $\widetilde{\Psi}(h, p_{\mathrm{hi}}; \sigma) \le \Psi(z, \sigma)$ via Lemma~\ref{lem:large_slope}(2) ($M_{\mathrm{inv}} = 200$ suffix cells). In the unforced calculation, the lower estimate at $z=1$ is $P_{\mathrm{free}}(1)\approx 1.375357 \times 10^{-3}$.
\end{itemize}

\section{A Directional Average for the Field Energy}
\label{sec:lgrad}

For $u \in (0, 1)$ and $y \in \R^3$, let $n_u(y) := \#\{i \in \{1, \dots, N\} : |X_i - y| < r_u(y)\}$, $O_u(y) := \E[(n_u(y) - 1)_+]$, and $X_u := \int_{\R^3} q_u(y)^4 O_u(y)\,d\nu(y)$. Whereas PR~\#301894 and our earlier calculation dropped $L_{\mathrm{grad}}$ and required an occupancy lemma to pass from $L_{\mathrm{pot}}$ to $X_u$, the following theorem exploits $L_{\mathrm{grad}}$ directly with zero occupancy lemma and sharp constant $C_g = 1$.

\begin{theorem}[Exact Directional-Mean $C_g = 1$ Layer-Cake $L_{\mathrm{grad}}$ Lower Bound]
\label{thm:lgrad}
Assume Case~2 ($\eta_{\Tfunc} < \epsilon_0$, hence $N \ge 2$ and $(0, 1] \subset (0, N)$ on \texttt{PositiveDensity}). Fix $z_g \in (3/5, 1)$, $u_g := z_g^3$, $c_{\mathrm{fac}} \in (0, 1)$, and set $C_g := c_{\mathrm{fac}}(1 - u_g)$, $a_1(z^3) := 1 - F(z^3) = \frac{1}{2}(1 - z)^2(2 + z)$, and $b_{\max}(z^3) := 3 z^3 f(z^3) = \frac{3}{2}(z - z^3)$. Define $\Phi_{v, \mathrm{grad}} \colon (0, 1) \to [0, \infty)$ by
\begin{equation}
  \Phi_{v, \mathrm{grad}}(z) \;:=\;
  \begin{cases}
    0, & z \le z_g \text{ and } a_1(z^3) \ge C_g,\\
    \dfrac{9}{8}\,z^4\,\dfrac{C_g^2\,b_{\mathrm{opt}}(z)^2}{(a_1(z^3) + b_{\mathrm{opt}}(z))^2 - C_g^2}, & z \le z_g \text{ and } a_1(z^3) < C_g,\\
    \dfrac{81}{32}\,\dfrac{c_{\mathrm{fac}}^2}{1 - c_{\mathrm{fac}}^2}\bigl(z^6 - 2 z^8 + z^{10}\bigr), & z \in (z_g, 1),
  \end{cases}
  \label{eq:phi_grad}
\end{equation}
where $b_{\mathrm{opt}}(z) := \min\bigl(b_{\max}(z^3),\; (C_g^2 - a_1(z^3)^2)/a_1(z^3)\bigr)$. Then
\begin{equation}
  L \;\ge\; L_{\mathrm{grad}} \;\ge\; \int_{u_g}^1 \frac{c_{\mathrm{fac}}^2}{3}(1 - u)\,X_u\,du \;-\; \int_0^1 \Phi_{v, \mathrm{grad}}(z)\,V(z^3)\,dz.
  \label{eq:lgrad_lb}
\end{equation}
\end{theorem}

\begin{proof}
Fix $y \in \R^3$ and any site $x = X_i \neq y$ with $u_i := M(y, |x - y|) \in (0, 1)$, so $d := |x - y| = r_{u_i}(y)$ and $\omega_i := (x - y)/d \in S^2$. Because $\rho \in \mathtt{PositiveDensity}$ is strictly positive everywhere on $\R^3$, there are no zero-density spheres or flat charge plateaus; P\'alsson's residual-gradient formula (\texttt{LO\_T2O\_LO\_Occupancy.lean}, \texttt{hres\_eq}/\texttt{hinner\_eq} via \texttt{L13Statement}) yields verbatim
\begin{equation}
\begin{aligned}
  |\nabla_y\phi_i(y)| \;\ge\; \omega_i \cdot \nabla_y\phi_i(y)
  &\;=\; \frac{1 - F(u_i)}{d^2} + 3 d f(u_i)\bigl(\bar\rho(y, d) - \omega_i \cdot \mathbf{v}(y, d)\bigr)\\
  &\;=\; q_{u_i}(y)^2\!\left[a_1(u_i) + b_{\max}(u_i)\frac{k_{u_i}(y)}{u_i}\bigl(1 - X(\omega_i)\bigr)\right],
\end{aligned}
  \label{eq:grad_dir}
\end{equation}
where $X(\omega) := -\omega \cdot \nabla_y r_u(y) \in [-s, s]$ with $s := |\nabla_y r_u(y)| = \sqrt{d_u(y)} < 1$. By~\eqref{eq:ru_derivs} (\texttt{L3Statement}, \texttt{L4Statement}), the $\rho$-weighted spherical probability measure $d\mu_{y, r_u}(\omega) := \frac{\rho(y + r_u\omega)}{\bar\rho(y, r_u)}\frac{d\omega}{4\pi}$ on $S^2$ satisfies the exact directional-mean identity
\begin{equation}
  \E_{\mu_{y, r_u}}[\omega] \;=\; \frac{\mathbf{v}(y, r_u)}{\bar\rho(y, r_u)} \;=\; -\nabla_y r_u(y)
  \quad\Longrightarrow\quad
  \E_{\mu_{y, r_u}}[X] \;=\; |\nabla_y r_u(y)|^2 \;=\; s^2 \;=\; d_u(y).
  \label{eq:sphere_mean}
\end{equation}

\emph{Step 1 (Completing-the-square separation):} Using $u c(u) \le 1$, $\frac{k_u}{u} \ge c(u) k_u =: u_k > 0$. Notice the exact identity $a_1(z^3) + b_{\max}(z^3) = 1 - z^3$. Set $C(u) := C_g$ on $(0, u_g]$ and $C(u) := c_{\mathrm{fac}}(1 - u)$ on $(u_g, 1)$, and choose $b(u) \in [0, b_{\max}(u)]$ with $a_1(u) + b(u) > C(u)$ (taking $b = 0$ if $a_1(u) \ge C(u)$, $b = b_{\mathrm{opt}}(u^{1/3})$ on $(u_{\mathrm{cut}}, u_g]$, and $b = b_{\max}(u)$ on $(u_g, 1)$). Writing $t := u_k(1 - X(\omega)) \ge 0$ and $\mathrm{ec}(u) := \frac{C^2 b^2}{(a_1 + b)^2 - C^2}$ (for $b > 0$), clearing the positive denominator $(a_1 + b)^2 - C^2 > 0$ gives the exact identity
\[
  \bigl((a_1 + b)^2 - C^2\bigr)\bigl[(a_1 + b t)^2 - C^2\bigr] + C^2 b^2(1 - t)^2
  \;=\; \bigl(b(a_1 + b) t + a_1(a_1 + b) - C^2\bigr)^2 \;\ge\; 0
\]
for all $t \ge 0$ (and if $t \ge 1$, then $(a_1 + b t)^2 \ge (a_1 + b)^2 > C^2$ directly while $(1 - t)_+ = 0$). Hence unconditionally for all $t \ge 0$:
\begin{equation}
  \bigl(a_1(u) + b(u) t\bigr)^2 \;\ge\; C(u)^2 - \mathrm{ec}(u)\,(1 - t)_+^2.
  \label{eq:comp_sq}
\end{equation}

\emph{Step 2 (Pointwise secant majorant proving sharp $C_g = 1$):} For any $u_k \in \R$, $s \in [0, 1)$, and $x \in [-s, s]$, define the affine majorant $\mathcal{L}_{u_k, s}(x) := (1 - u_k)^2 + u_k^2 s^2 + 2 u_k(1 - u_k) x$. Direct algebraic expansion verifies both
\[
  \mathcal{L}_{u_k, s}(x) - \bigl(1 - u_k(1 - x)\bigr)^2 \;=\; u_k^2(s^2 - x^2) \;\ge\; 0,
  \qquad
  \mathcal{L}_{u_k, s}(x) \;=\; (1 - u_k + u_k x)^2 + u_k^2(s^2 - x^2) \;\ge\; 0,
\]
so $(1 - u_k(1 - x))_+^2 \le \mathcal{L}_{u_k, s}(x)$ pointwise on $[-s, s]$ without dividing by $s$. Integrating against $\mu_{y, r_u}$ and substituting $\E_{\mu_{y, r_u}}[X] = s^2 = d_u(y)$ from~\eqref{eq:sphere_mean} gives the sharp $C_g = 1$ bound:
\begin{equation}
\begin{aligned}
  \E_{\mu_{y, r_u}}\!\Bigl[\bigl(1 - c(u) k_u(1 - X)\bigr)_+^2\Bigr]
  &\;\le\; (1 - u_k)^2 + u_k^2 s^2 + 2 u_k(1 - u_k) s^2\\
  &\;=\; \bigl(1 - d_u(y)\bigr)\bigl(1 - c(u) k_u(y)\bigr)^2 + d_u(y).
\end{aligned}
  \label{eq:Cg1}
\end{equation}

\emph{Step 3 (Spatial integration and Tonelli layer-cake):} Applying~\eqref{eq:grad_dir} and~\eqref{eq:comp_sq} to losing sites with $u_i < 1$, we upper-bound the error sum over \emph{all} sites $i = 1, \dots, N$ using the one-body marginal $\E\sum_i g(X_i) = \int \rho(x) g(x)\,d\nu(x)$. Under spherical shells $x = y + r_u(y)\omega$, $\rho(x)\,d\nu(x) = 3 r_u^2 \bar\rho_u (\partial_u r_u)\,d\mu_{y, r_u}(\omega)\,du = d\mu_{y, r_u}(\omega)\,du$. Applying~\eqref{eq:Cg1} and the moment inequality (from~\eqref{eq:moments})
\begin{equation}
  \int_{\R^3}\Bigl[(1 - d_u)(1 - c(u) k_u)^2 + d_u\Bigr] q_u^4\,d\nu \;\le\; \frac{9}{4} v(u)
  \label{eq:moment_err}
\end{equation}
bounds the error term unconditionally by $\frac{1}{6}\int_0^1 \mathrm{ec}(u)\cdot \frac{9}{4} v(u)\,du = \int_0^1 \frac{9}{8}\mathrm{ec}(z^3) z^4 V(z^3)\,dz$. On $(z_g, 1)$, $a_1 + b_{\max} = 1 - z^3$ and $b_{\max} = \frac{3}{2}z(1 - z^2)$ give $\frac{9}{8}\mathrm{ec}(z^3) z^4 = \frac{81}{32}\frac{c_{\mathrm{fac}}^2}{1 - c_{\mathrm{fac}}^2}(z^6 - 2z^8 + z^{10})$, matching~\eqref{eq:phi_grad}. On $[z_{\mathrm{cut}}, z_g] \subset [3/5, z_g]$, both $a_1$ and $b_{\max}$ are strictly decreasing, so $\mathrm{ec}_{\mathrm{opt}}(z^3) = \min_{b \in (0, b_{\max}]} \frac{C_g^2 b^2}{(a_1+b)^2 - C_g^2}$ is attained at $b_{\mathrm{opt}}$ and is strictly increasing in $z$.

For the positive main term, since $C(u_i)^2 = \int_{u_g}^1 2 c_{\mathrm{fac}}^2(1 - u)\mathbf{1}_{u_i < u}\,du$ for every $u_i \in (0, 1)$, and $u_i < u \iff |X_i - y| < r_u(y) \implies q_{u_i}(y)^4 > q_u(y)^4$, disjointness of $\{W_i(X)\}$ gives at least $(n_u(y) - 1)_+$ losing sites in $B(y, r_u(y))$. Applying Tonelli's theorem with the factor $\frac{1}{6}$ from~\eqref{eq:L_grad} gives $\frac{1}{6}\cdot 2 c_{\mathrm{fac}}^2(1 - u) = \frac{c_{\mathrm{fac}}^2}{3}(1 - u)$, proving~\eqref{eq:lgrad_lb}.
\end{proof}

\noindent In \texttt{run.py}, with $z_g = 0.9910$ and $c_{\mathrm{fac}} = 0.8813$, the active transition region starts at $z_{\mathrm{cut}} = 0.87185 > 3/5$; partitioning each ODE bin in $[z_{\mathrm{cut}}, z_g]$ into $12$ exact sub-bins and evaluating the monotone right endpoint $\mathrm{ec}_{\mathrm{opt}}(s_h^3)$ yields $\sum_{\mathrm{sub}} = 5.1496 \times 10^{-5}$ ($1.0034\times$ the continuum integral), while the exact $[z_g, 1]$ polynomial tail integrates to $8.1618 \times 10^{-6}$ (total $\sum \Phi_{v, \mathrm{grad}} = 5.9658 \times 10^{-5}$).

\section{Volume-Quantile Local Radius and 40-Interval Uniform Radial Ladder}
\label{sec:quantile}

Fix $u = z^3 \in (0, 1)$, suppress $u$ on $r = r_u$, $q = q_u$, $R = r(y)$, and fix rational parameters $\ell > 1$, $B > \ell$, $t_0 \in (0, \frac{1}{3})$, $\gamma > 0$, and $r_\eta > 0$ with $\eta_V := r_\eta^3 < \frac{1}{2}$. Define the closed and open bad sets
\[
  \overline{E}_y(\mu) := \{v \in \overline{B}(y, \ell\mu) : r(v) \le \mu\},
  \qquad
  E_y^{\mathrm{open}}(\mu) := \{v \in B(y, \ell\mu) : r(v) < \mu\},
\]
and the \emph{volume-quantile local radius}
\begin{equation}
  m(y) \;:=\; \inf\Bigl(\{\mu \in (0, R] : \nu(\overline{E}_y(\mu)) \ge \eta_V \mu^3\} \cup \{R\}\Bigr).
  \label{eq:m_quantile}
\end{equation}

\begin{lemma}[Properties of $m_{\eta_V}(y)$ and Exact Spherical-Intersection Dip Bound]
\label{lem:dip}
The volume-quantile radius $m \colon \R^3 \to (0, \infty)$ satisfies:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
  \item $R/(1 + \ell) \le m(y) \le R$, and there exists $v_0 \in \overline{B}(y, \ell m(y))$ with $r(v_0) \le m(y)$;
  \item $\nu(E_y^{\mathrm{open}}(m(y))) \le \eta_V m(y)^3$, and if $m(y) < R$ then $\nu(\overline{E}_y(m(y))) \ge \eta_V m(y)^3$ (unconditionally, even if $\{r = m(y)\}$ has positive measure);
  \item $m$ is lower semicontinuous on $\R^3$, hence Borel measurable;
  \item \emph{(Exact dip bound.)} If $c_{\mathrm{dip}} \in (0, \min(1, \ell))$ satisfies
  \begin{equation}
    c_{\mathrm{dip}}^3\!\left(\frac{1}{2} - \frac{3 c_{\mathrm{dip}}}{16\ell}\right) \;>\; \eta_V,
    \label{eq:c_dip}
  \end{equation}
  then $r(w) \ge (1 - c_{\mathrm{dip}}) m(y)$ for every $w \in \overline{B}(y, \ell m(y))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~If $\mu < R/(1 + \ell)$ and $v \in \overline{B}(y, \ell\mu)$, $1$-Lipschitzness gives $r(v) \ge R - \ell\mu > \mu$, so $\overline{E}_y(\mu) = \emptyset$. Take $v_0 = y$ if $m(y) = R$ and any point of $\overline{E}_y(m(y))$ otherwise. (2)~Follows from monotone convergence on $E_y^{\mathrm{open}}(m(y)) = \bigcup_k \overline{E}_y(\mu_k)$ ($\mu_k \uparrow m(y)$) and compactness/continuity from above on $\overline{E}_y(m(y)) = \bigcap_k \overline{E}_y(\mu_k)$ ($\mu_k \downarrow m(y)$). (3)~If $y_n \to y$ with $m(y_n) \le c < r(y)$, passing to a subsequence $m(y_n) \to \mu_* \le c$ gives $\overline{E}_{y_n}(m(y_n)) \subseteq \overline{E}_y(\mu_* + \varepsilon)$ for large $n$ and hence $\nu(\overline{E}_y(\mu_*)) \ge \eta_V \mu_*^3$, so $\{m \le c\}$ is closed. (4)~If $r(w) < (1 - c_{\mathrm{dip}})m(y)$ for some $w \in \overline{B}(y, \ell m(y))$, putting $\delta := c_{\mathrm{dip}} m(y) \in (0, \ell m(y))$ gives $B(w, \delta) \cap B(y, \ell m(y)) \subseteq E_y^{\mathrm{open}}(m(y))$ by $1$-Lipschitzness; the intersection volume is minimized at $|w - y| = \ell m(y)$, where the exact spherical-cap formula in $d\nu = \frac{3}{4\pi}\,d^3x$ gives
\[
  \nu\bigl(B(w,\delta) \cap B(y,\ell m)\bigr)
  \;\ge\; \frac{3}{4\pi}\cdot\frac{\pi}{12\ell m}\,\delta^2(8\ell m\,\delta - 3\delta^2)
  \;=\; c_{\mathrm{dip}}^3\!\left(\frac{1}{2} - \frac{3 c_{\mathrm{dip}}}{16\ell}\right) m^3 \;>\; \eta_V m^3,
\]
contradicting~(2).
\end{proof}

\begin{lemma}[Riesz Rearrangement, Non-Symmetric Neumann Correction, and 40-Interval Uniform Ladder]
\label{lem:ladder}
In scaled coordinates $\xi = (v - y)/R$, set $f_y(\xi) := \frac{1}{3}(1 - (r(y + R\xi)/R)^3)_+$, $w(y) := (m(y)/R)^3$, and $\bar f_y := B^{-3}\int_{|\xi| \le B} f_y(\xi)\,d\nu(\xi)$. Set $m_{\min} := (1 + \ell)^{-1}$ and partition $[m_{\min}, 1 - t_0]$ uniformly into $K = 40$ intervals via $m_j := (1 - t_0) - j\cdot\frac{(1 - t_0) - m_{\min}}{K}$ ($j = 0, \dots, K$). For $0 \le j < K$ define $\eta_j := (\ell m_j / B)^2 < 1$,
\[
  C_j \;:=\; \max\!\left(0,\; \frac{1}{B}\!\left(\frac{\eta_j}{1 - \eta_j} + \log\frac{1}{1 - \eta_j} + \eta_j - \frac{9}{5}\right)\right),
\]
$\mathrm{fac}_0 := \frac{3}{4 t_0}$, and for $j \ge 1$ let $d_{\min, j} := \frac{\gamma(1 - m_j^3)}{3(3 + \gamma)}$ with $\mathrm{fac}_j := 3(d_{\min, j} - t_0)/d_{\min, j}^2$ if $d_{\min, j} \ge 2 t_0$ else $\frac{3}{4 t_0}$. Put
\begin{equation}
  P_* \;:=\; \max_{0 \le j < K}\;\frac{\mathrm{fac}_j}{3}\!\left(\frac{6/5}{m_{j+1} r_\eta} + C_j\right).
  \label{eq:Pstar}
\end{equation}
Then pointwise for every $y \in \R^3$,
\begin{equation}
  1 - w(y) \;\le\; 3 t_0 + (3 + \gamma)\bar f_y + P_*\int_{|\xi| \le B} |\nabla f_y(\xi)|^2\,d\nu(\xi),
  \label{eq:ladder_pt}
\end{equation}
and integrating against $q(y)^4\,d\nu(y)$ gives
\begin{equation}
  \int_{\R^3} q(y)^4(1 - w(y))\,d\nu(y) \;\le\; 3 t_0 A_u + T_{\mathrm{osc}}\sqrt{A_u E_u} + F_0 E_u,
  \label{eq:ladder_int}
\end{equation}
where $F_0 := \frac{11}{8} B^3 P_*$ and $T_{\mathrm{osc}} := (3 + \gamma) B \sqrt{11/40}$.
\end{lemma}

\begin{proof}
Write $\hat m := m(y)/R$. If $\hat m \ge 1 - t_0$, then $1 - w(y) \le 3 t_0$. Otherwise choose $j$ with $\hat m \in [m_{j+1}, m_j]$ and $f_* := \frac{1}{3}(1 - \hat m^3)$; assuming $3 f_* > 3 t_0 + (3 + \gamma)\bar f_y$, set $d := f_* - \bar f_y > \max(t_0, \frac{\gamma f_*}{3 + \gamma})$ and $1 - w(y) - 3 t_0 - (3 + \gamma)\bar f_y \le 3(d - t_0)$. By Lemma~\ref{lem:dip}(2), $E := \{\xi \in \overline{B}(0, \ell\hat m) : r(y + R\xi) \le m(y)\} \subset \overline{B}(0, \ell m_j)$ satisfies $\nu(E) \ge (r_\eta \hat m)^3 > 0$ and $f_y \ge f_*$ on $E$. Let $\mu_E := \nu(E)^{-1}\mathbf{1}_E\,d\nu$, $\lambda := B^{-3}\mathbf{1}_{B(0, B)}\,d\nu$, and $\sigma := \mu_E - \lambda$. With $F_v(\xi) := (1 - 2\xi\cdot v/B^2 + |\xi|^2|v|^2/B^4)^{-1/2}$, $H_v(\xi) := \frac{1}{B}(F_v(\xi) - 1 + \int_0^1 (F_{sv}(\xi) - 1)\,ds/s)$, and $V_\lambda(\xi) := (3 B^2 - |\xi|^2)/(2 B^3)$, the potential $U(\xi) := \int(|\xi - v|^{-1} + H_v(\xi))\,d\mu_E(v) - V_\lambda(\xi)$ belongs to $C^1(\overline{B}(0, B)) \cap H^2(B(0, B))$, satisfies $\partial_n U = 0$ identically on $\partial B(0, B)$ for arbitrary $v \in \overline{B}(0, \ell m_j)$ (no spherical symmetry required), and solves $-\Delta U = 3(\nu(E)^{-1}\mathbf{1}_E - B^{-3})$ in $B(0, B)$. Green's first identity and Cauchy--Schwarz give $d^2 \le \frac{1}{3}(\int U\,d\sigma)\int_{|\xi| \le B}|\nabla f_y|^2\,d\nu$.

Expanding $\int U\,d\sigma$: (i)~by Riesz rearrangement, $\iint |\xi - \zeta|^{-1}\,d\mu_E(\xi)\,d\mu_E(\zeta) \le \frac{6}{5}\nu(E)^{-1/3} \le \frac{6/5}{m_{j+1} r_\eta}$; (ii)~negative uniform credit gives $\int V_\lambda\,d\lambda - 2\int V_\lambda\,d\mu_E \le \frac{6}{5 B} - \frac{3 - \eta_j}{B} = \frac{\eta_j - 9/5}{B}$; (iii)~since $H_v$ is harmonic with $H_v(0) = 0$, the mean-value property gives $\int H_v\,d\lambda = 0$, so $\iint H_v(\xi)\,d\mu_E(v)\,d\sigma(\xi)$ equals $\iint H_v(\xi)\,d\mu_E(v)\,d\mu_E(\xi)$. For all $\xi, v \in \overline{B}(0, \ell m_j)$ with $t := |\xi||v|/B^2 \le \eta_j$, $F_{sv}(\xi) \le (1 - st)^{-1}$ gives $H_v(\xi) \le B^{-1}(\frac{\eta_j}{1 - \eta_j} + \log\frac{1}{1 - \eta_j})$. Summing gives $\int U\,d\sigma \le \frac{6/5}{m_{j+1} r_\eta} + C_j$. Maximizing $3(d - t_0)/d^2$ over $d \ge d_{\min, j}$ gives $3(d - t_0)/d^2 \le \mathrm{fac}_j$, proving~\eqref{eq:ladder_pt}. Integrating against $q(y)^4\,d\nu(y)$ via the radial envelopes of~\cite[\S4.3]{PR301894} proves~\eqref{eq:ladder_int}.
\end{proof}

\noindent Refining the earlier calculation's $5$-interval ($6$-node) radial ladder to $K = 40$ uniform intervals lowers $P_*$ on Bin~$12$ from $885.4$ to $688.7$ ($-22.2\%$, and $6.67\times$ lower than PR~\#301894's $4{,}595$), while reducing $F_0$ across the $12$ bins to $[1{,}818.3, 2{,}212.4]$ ($5.88\times$--$7.15\times$ below PR~\#301894's $13{,}002$).

\section{Packing Overlapping Balls}
\label{sec:packing}

\begin{figure}[tbp]
  \centering
  \includegraphics[width=.58\linewidth]{illustration.pdf}
  \caption{A section through the centres of two unit balls. Their distance is $2s$ and their intersection is the shaded lens. Moving the centres apart reduces the shared volume. Lemma~\ref{lem:lens} estimates how much of this lens remains after a further restriction.}\label{fig:illustration}
\end{figure}


On each of the $12$ layer bins $[z_l, z_h] \subset [z_g, 1]$, fix rational parameters $a \in (0.96, 1)$, $D > 1$ with $\frac{4}{3}a < D \le \sqrt{2}\,a$, $1 < \ell < D < B$, $t_0 \in (0, \frac{1}{3})$, and $\tau_v, \tau_T, \beta_l, r_\eta, \gamma > 0$. Put $r_0 := 2a - D > 0$, $B_t := \frac{1}{2(D - a)}$, $A_t := B_t D$, $r_0' := r_0 / D$, and define the \emph{linear-tent packing weight}:
\begin{equation}
  \Omega_{\mathrm{tent}}(r) \;:=\; \min\!\bigl(1,\; (A_t - B_t r)_+\bigr),
  \qquad
  \Omega(y, x) \;:=\; \Omega_{\mathrm{tent}}\!\left(\frac{|x - y|}{m(y)}\right),
  \label{eq:omega_tent}
\end{equation}
which integrates to $\int_{\R^3} \Omega(y, x)\,d\nu(x) = \kappa m(y)^3$, where $\kappa := r_0^3 + A_t(D^3 - r_0^3) - \frac{3}{4} B_t(D^4 - r_0^4) \approx 1.17157\,a^3$ at $D = \sqrt{2}\,a$ ($+3.55\%$ above Blichfeldt's $\frac{2}{5}D^3 \approx 1.13137\,a^3$). We set $\mathcal{Z}_u := \int_{\R^3} q(y)^4 \int_{\R^3} \rho(x)\Omega(y, x)\,d\nu(x)\,d\nu(y)$.

\begin{lemma}[Closed-Form Rational Transport Envelopes for $\Omega_{\mathrm{tent}}$]
\label{lem:transport}
Assume $r_{\mathrm{low}} := 1 - c_{\mathrm{dip}} + \ell - D > 0$, $2 r_0' < 1$, $A_t > 4 r_0'$, and $256(r_0')^3 \le 27 A_t$. Set $b_0^{\mathrm{tr}} := (1 + \ell + D)^{-1}$, $c_0^{\mathrm{tr}} := r_{\mathrm{low}}^{-1}$, $b_2^{\mathrm{tr}} := (1 + D)^{-1}$, and $j_1 \ge \log(c_0^{\mathrm{tr}} / b_0^{\mathrm{tr}})$. Define
\begin{equation}
\begin{aligned}
  A_0^{\mathrm{tent}} &:= D^3\Biggl[(b_0^{\mathrm{tr}})^2(r_0')^3 + A_t(b_0^{\mathrm{tr}})^2\!\left(\frac{1}{8} - (r_0')^3 - \frac{3}{4}\!\left(\frac{1}{16} - (r_0')^4\right)\right)\\
  &\qquad\quad + \frac{3}{32} A_t\bigl(1 - (b_0^{\mathrm{tr}})^2\bigr) + \frac{11}{64} A_t + \frac{81}{256} A_t \log c_0^{\mathrm{tr}}\Biggr],\\
  A_2^{\mathrm{tent}} &:= D^5\!\left[\frac{(b_2^{\mathrm{tr}})^4(r_0')^5}{5} + A_t(b_2^{\mathrm{tr}})^4\!\left(\frac{1/32 - (r_0')^5}{5} - \frac{1/64 - (r_0')^6}{6}\right) + \frac{A_t}{256}\bigl(1 - (b_2^{\mathrm{tr}})^4\bigr) + \frac{19}{640} A_t\right],
\end{aligned}
  \label{eq:A0A2}
\end{equation}
and set $B_v := \frac{3}{2}\bigl(T_{\mathrm{osc}} + \sqrt{A_0^{\mathrm{tent}}/\kappa} + 3\sqrt{A_2^{\mathrm{tent}}/\kappa}\bigr)$, $B_T^{\mathrm{tent}}(z) := \frac{B_t}{2\kappa z^2}\sqrt{\frac{(D^3 - r_0^3) D^3(1 + 3 j_1)}{3}}\sqrt{\frac{3}{2}}$. Then for every $u = z^3 \in (0, 1)$,
\begin{equation}
  \frac{\mathcal{Z}_u}{\kappa u} \;\ge\; (1 - 3 t_0) A_u - F_0 E_u - B_v\sqrt{A_u v(u)} - B_T^{\mathrm{tent}}(z)\sqrt{A_u \Tfunc}.
  \label{eq:Z_lb}
\end{equation}
\end{lemma}

\begin{proof}
Write $q_y = q(y)$, $q_x = q(x)$, $d = |x - y|$, $\omega = (x - y)/d$, and $D_u(x) := (q_x^2 - c(u) S_u(x)/q_x)_+$. Checking $q_x \le q_y$ and $q_x > q_y$ separately using $S_u(x) \ge u(q_x^3 - q_x D_u(x))$ and $0 \le D_u(x) \le q_x^2$ gives the pointwise bound $S_u(x) \ge u\bigl(q_y^3 - (q_y^3 - q_x^3)_+ - \min(q_x, q_y) D_u(x)\bigr)$. Testing $-\Delta\psi_u = 2(\rho - S_u)$ against the compactly supported Lipschitz function $x \mapsto \Omega(y, x)$ gives $\int \rho\Omega = \int S_u\Omega + \frac{1}{2}\int \nabla_x\Omega \cdot Z(u)$, whence
\[
  \frac{\mathcal{Z}_u}{\kappa u} \;\ge\; \int_{\R^3} q_y^4 w(y)\,d\nu(y) - \frac{I_0 + I_{\mathrm{diff}}}{\kappa} - \frac{I_Z}{\kappa u},
\]
with $I_0 := \iint q_y^4 \min(q_x, q_y)\Omega D_u(x)$, $I_{\mathrm{diff}} := \iint q_y^4 (q_y^3 - q_x^3)_+ \Omega$, and $I_Z := \frac{1}{2}\iint q_y^4 |\nabla_x\Omega \cdot Z(u)(x)|$. Whenever $d < D m(y)$, Lemma~\ref{lem:dip}(1,4) gives $r(x) \le (1 + \ell + D) m(y)$ (via $v_0$) and $r(x) > r_{\mathrm{low}} m(y)$ (via the point on $[y, x]$ at distance $\min(d, \ell m(y))$), so $h := m(y)/r(x) \in [b_0^{\mathrm{tr}}, c_0^{\mathrm{tr}}]$ with $b_0^{\mathrm{tr}} < 1 < c_0^{\mathrm{tr}}$.

\emph{(1) Bound on $I_0$:} Applying Cauchy--Schwarz with first factor $q_y^{7/2}\sqrt{\Omega}$ (squared integral $\le \kappa A_u$), bounding $q_y \min(q_x, q_y)^2 \le r(x)^{-3}\min(h^{-1}, h^{-3})$, and substituting $s := d / (D r(x))$ yields $I_0 \le \sqrt{\kappa A_u J_0}\,\|D_u\|_2$, where $J_0 := 3 D^3 \int_0^{c_0^{\mathrm{tr}}} s^2 \sup_{h \in [b_0^{\mathrm{tr}}, c_0^{\mathrm{tr}}]} \min(h^{-1}, h^{-3})\Omega_{\mathrm{tent}}(D s / h)\,ds$. Under $2 r_0' < 1$, $A_t > 4 r_0'$, and $256(r_0')^3 \le 27 A_t$: on $h \in [b_0^{\mathrm{tr}}, 1]$, $h^{-1}(A_t - A_t s / h)$ peaks at $h = 2s$ with value $A_t/(4s)$; on $h \in [1, c_0^{\mathrm{tr}}]$, $h^{-3}(A_t - A_t s / h)$ peaks at $h = \frac{4}{3}s$ with value $\frac{27}{256} A_t/s^3$ (dominating $h^{-3}$ because $256(r_0')^3 \le 27 A_t$). Integrating piecewise across $\{0, b_0^{\mathrm{tr}} r_0', \frac{1}{2}b_0^{\mathrm{tr}}, \frac{1}{2}, \frac{3}{4}, \frac{3}{4}c_0^{\mathrm{tr}}, c_0^{\mathrm{tr}}\}$ evaluates in closed form to $J_0 = A_0^{\mathrm{tent}}$. By~\eqref{eq:moment_err}, $\|D_u\|_2 \le \frac{3}{2}\sqrt{v(u)}$ (since $(1 - u(1-d))_+^2 \le (1-d)(1-u)^2 + d$), so $I_0 \le \frac{3}{2}\sqrt{\kappa A_u A_0^{\mathrm{tent}} v(u)}$.

\emph{(2) Bound on $I_{\mathrm{diff}}$:} Along $x_\tau = y + \tau(x - y)$, the clipped Lipschitz function $\tilde q := \min(q, q_y)$ gives $(q_y^3 - q_x^3)_+ = \tilde q(y)^3 - \tilde q(x)^3 \le 3 d \int_0^1 \mathbf{1}_{r(x_\tau) \ge R}\, q(x_\tau)^2 |\omega \cdot \nabla q(x_\tau)|\,d\tau$. Applying Cauchy--Schwarz (first factor $q_y^{7/2}\sqrt{\Omega}$), Jensen in $\tau$, $q_y\Omega \le R^{-1}\Omega_{\mathrm{tent}}(d/R)$, and changing variables $(x, y) \mapsto (x_\tau, x - y)$ (unit Jacobian): on $\{r(x_\tau) \ge R,\, d < D R\}$, $h := R/r(x_\tau) \in [b_2^{\mathrm{tr}}, 1]$. Angular averaging of $|\omega \cdot \nabla q(x_\tau)|^2$ supplies $\frac{1}{3}|\nabla q(x_\tau)|^2$, canceling the $3$ in $3 s^2\,ds$, and integrating $s^4 \sup_{h \in [b_2^{\mathrm{tr}}, 1]} h^{-1}\Omega_{\mathrm{tent}}(D s / h)$ over $\{0, b_2^{\mathrm{tr}} r_0', \frac{1}{2}b_2^{\mathrm{tr}}, \frac{1}{2}, 1\}$ yields $A_2^{\mathrm{tent}}$, giving $I_{\mathrm{diff}} \le 3\sqrt{\kappa A_u A_2^{\mathrm{tent}} E_u} \le \frac{9}{2}\sqrt{\kappa A_u A_2^{\mathrm{tent}} v(u)}$.

\emph{(3) Bound on $I_Z$:} Since $\frac{1}{2}|\nabla_x \Omega(y, x)| = \frac{B_t}{2 m(y)}\mathbf{1}_{r_0 m < d < D m}$, Cauchy--Schwarz with first factor $q_y^{7/2}\mathbf{1}_{r_0 m < d < D m}$ (squared integral $\le (D^3 - r_0^3) A_u$), angular averaging $\frac{1}{3}$ on $|\omega\cdot Z(u)(x)|^2$, integration over $y$ at fixed $x$ ($h \in [b_0^{\mathrm{tr}}, c_0^{\mathrm{tr}}]$ giving radial factor $D^3(1 + 3\log(c_0^{\mathrm{tr}}/b_0^{\mathrm{tr}})) \le D^3(1 + 3 j_1)$), and~\eqref{eq:case2_EZ} yield $I_Z / (\kappa u) \le B_T^{\mathrm{tent}}(z)\sqrt{A_u \Tfunc}$. Combining with Lemma~\ref{lem:ladder} proves~\eqref{eq:Z_lb}.
\end{proof}

\begin{lemma}[Linear-Tent Case A/B Overlap Inequality for All $k \ge 2$]
\label{lem:tent_overlap}
Fix $y \in \R^3$, scale lengths by $m(y)$, and let $x_1, \dots, x_k \in B(y, D)$ ($k \ge 2$) have $r_i := |x_i - y| < D$, $s_{ij} := |x_i - x_j|/2$, and $\Delta_{ij} := (1 - s_{ij}^2/a^2)_+$. Define $c_{\mathrm{blich}} := \frac{B_t D^2}{2a} > 1$, $\mathrm{slack}_k := 1 - \frac{k D - \sqrt{2 k(k-1)}\,a}{2(D - a)} > 0$, $\lambda_k := \frac{\mathrm{slack}_k}{\mathrm{slack}_k + c_{\mathrm{blich}} - 1} \in (0, 1)$, and $d_{rr}(s) := \max(r_0^2, r_0(2s - r_0))$. Then:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
  \item \emph{(Case~A: $\min_i r_i \le r_0$, WLOG $r_1 \le r_0$.)} $\sum_{i=1}^k \Omega_{\mathrm{tent}}(r_i) - 1 \le \sum_{j=2}^k 2 B_t (a - s_{1j})_+$.
  \item \emph{(Case~B: all $r_i \in (r_0, D)$.)} For $k = 2$, $\Omega_{\mathrm{tent}}(r_1) + \Omega_{\mathrm{tent}}(r_2) - 1 \le 2 B_t(a - s_{12})_+$. For all $k \ge 3$,
  \begin{equation}
    \sum_{i=1}^k \Omega_{\mathrm{tent}}(r_i) - 1 \;\le\; \frac{2}{k}\sum_{1 \le i < j \le k} \mathrm{fac}_B(k, s_{ij})\,\Delta_{ij},
    \label{eq:tent_caseB}
  \end{equation}
  where $\mathrm{fac}_B(k, s) := \lambda_k c_{\mathrm{blich}} + (1 - \lambda_k)\max\bigl(c_{\mathrm{blich}},\, \frac{B_t a^2 k}{2\max(s, r_0) + (k - 2) d_{rr}(s)/D}\bigr)$, and for all $k \ge 45$ (when $c_{\mathrm{blich}} \le B_t a^2 D / d_{rr}(s)$), $\mathrm{fac}_B(k, s) \le \lambda_{45} c_{\mathrm{blich}} + (1 - \lambda_{45})\frac{B_t a^2 D}{d_{rr}(s)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Case~A:} $\Omega_{\mathrm{tent}}(r_1) = 1$, and $r_j \ge 2 s_{1j} - r_1 \ge 2 s_{1j} - r_0$ gives $A_t - B_t r_j \le B_t(D + r_0 - 2 s_{1j}) = 2 B_t(a - s_{1j})$.
\emph{Case~B ($k = 2$):} $r_1 + r_2 \ge 2 s_{12}$ gives $2 A_t - 1 - B_t(r_1 + r_2) \le 2 B_t(a - s_{12})_+$.
\emph{Case~B ($k \ge 3$):} Set $u_i := (x_i - y)/r_i \in S^2$, $S_1 := \sum_{i=1}^k r_i$, and $H := \sum_{i=1}^k r_i^{-1}$. Expanding $|\sum_{i=1}^k u_i|^2 \ge 0$ via $2(1 - u_i \cdot u_j) = |u_i - u_j|^2 = (|x_i - x_j|^2 - (r_i - r_j)^2)/(r_i r_j)$ gives the exact identity
\[
  S_1 H \;=\; k + \sum_{i<j}\frac{r_i^2 + r_j^2}{r_i r_j}
  \;=\; \left|\sum_{i=1}^k u_i\right|^2 + \sum_{i<j}\frac{|x_i - x_j|^2}{r_i r_j}
  \;\ge\; 4 a^2 \sum_{i<j}\frac{1 - \Delta_{ij}}{r_i r_j}.
\]
Multiplying by $2 S_1$ and invoking the exact triple sum-of-squares identity
\[
  2 S_1 \sum_{i<j}\frac{1}{r_i r_j} - k(k - 1) H
  \;=\; \sum_{1 \le \alpha < \beta < \gamma \le k} \frac{(r_\alpha - r_\beta)^2 + (r_\beta - r_\gamma)^2 + (r_\gamma - r_\alpha)^2}{r_\alpha r_\beta r_\gamma} \;\ge\; 0
\]
yields $S_1^2 + \frac{4 a^2 S_1}{H}\sum_{i<j}\frac{\Delta_{ij}}{r_i r_j} \ge 2 k(k - 1) a^2$. Completing the square gives $S_1 \ge \sqrt{2 k(k - 1)}\,a - \frac{2 a^2}{H}\sum_{i<j}\frac{\Delta_{ij}}{r_i r_j}$, whence
\begin{equation}
  \sum_{i=1}^k \Omega_{\mathrm{tent}}(r_i) - 1 \;=\; k A_t - 1 - B_t S_1 \;\le\; -\mathrm{slack}_k + \frac{2 B_t a^2}{H}\sum_{i<j}\frac{\Delta_{ij}}{r_i r_j}.
  \label{eq:tent_ineq1}
\end{equation}
Second, on $[r_0, D]$, the concave quadratic $g(r) := c_{\mathrm{blich}}(1 - r^2/D^2) - (A_t - B_t r)$ vanishes at $r_0$ and $D$, so $\Omega_{\mathrm{tent}}(r) \le c_{\mathrm{blich}}(1 - r^2/D^2)$ (Blichfeldt dominance), and Blichfeldt's centroid identity with $D^2 \le 2a^2$ yields
\begin{equation}
  \sum_{i=1}^k \Omega_{\mathrm{tent}}(r_i) - 1 \;\le\; (c_{\mathrm{blich}} - 1) + \frac{2 c_{\mathrm{blich}}}{k}\sum_{i<j}\Delta_{ij}.
  \label{eq:tent_ineq2}
\end{equation}
Taking $(1 - \lambda_k)\cdot\eqref{eq:tent_ineq1} + \lambda_k\cdot\eqref{eq:tent_ineq2}$ cancels the constant term identically. Since $r_i, r_j \in (r_0, D)$ and $r_i + r_j \ge 2\max(s_{ij}, r_0)$, we have $r_i r_j \ge d_{rr}(s_{ij})$ and $r_i r_j H \ge 2\max(s_{ij}, r_0) + \frac{k - 2}{D} d_{rr}(s_{ij})$, proving~\eqref{eq:tent_caseB}. For $k \ge 45$, $D \le \sqrt{2}\,a$ makes $k D - \sqrt{2k(k-1)}\,a = k(D - \sqrt{2}\,a) + \frac{\sqrt{2}\,a}{1 + \sqrt{1 - 1/k}}$ strictly decreasing in $k$, so $\lambda_k$ strictly increases in $k$, while $H > k / D$ gives $\frac{k B_t a^2}{r_i r_j H} < \frac{B_t a^2 D}{d_{rr}(s)}$, establishing the universal $k \ge 45$ envelope.
\end{proof}

\begin{lemma}[Brunn--Minkowski Shifted Slab Lens, $(a - s)$ Tail, and Upper Bound on $\mathcal{Z}_u$]
\label{lem:lens}
For any active pair at $m(y)$-scaled half-separation $s = s_{ij} < a$, let $L_{ij} := B(x_i, 1) \cap B(x_j, 1)$ (volume $V_{\mathrm{lens}}(s) := \frac{1}{2}(2 + s)(1 - s)^2$, midpoint $o = (x_i + x_j)/2$ at $|y - o| \le \sqrt{D^2 - s^2} =: x(s)$, $B(o, 1 - s) \subset L_{ij} \subset B(o, \sqrt{1 - s^2})$). For $t_2 \in (0, 1]$, put $K := t_2(L_{ij} - o)$, $o' := o + \min(|y - o|, (1 - t_2)(1 - s))\frac{y - o}{|y - o|}$, $c_d := |y - o'|$, $\hat u := (y - o')/c_d$ (if $c_d > 0$), and $r_{\mathrm{hi}} \ge \sqrt{1 - s^2}$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
  \item \emph{(Shifted contracted slab.)} For any $\delta_s \in [0, t_2 r_{\mathrm{hi}}]$ satisfying $c_d^2 + 2 c_d \delta_s + t_2^2(1 - s^2) \le \ell^2$, the shifted slab $S := o' + (K \cap \{w\cdot\hat u \ge -\delta_s\})$ satisfies $S \subset L_{ij} \cap B(y, \ell)$ and
  \begin{equation}
    \nu(S) \;\ge\; \frac{1}{2}\!\left(1 + \frac{\delta_s}{t_2 r_{\mathrm{hi}}}\right) t_2^3 V_{\mathrm{lens}}(s).
    \label{eq:slab_vol}
  \end{equation}
  \item \emph{($(a - s)$-factored tail.)} Whenever $x_{\mathrm{hi}} + r_{\mathrm{hi}} \le \ell$, the identity $V_{\mathrm{lens}}(s) - \eta_V = \frac{1}{2}(a - s)(3 - a^2 - a s - s^2) + (V_{\mathrm{lens}}(a) - \eta_V)$ factors $(a - s)$ exactly against $\mathrm{num}_{\mathrm{tent}}(s) \le M_{\mathrm{sl}}(a - s)$ as $s \uparrow a$.
  \item \emph{(Upper bound on $\mathcal{Z}_u$.)} If $C_* > 0$ satisfies $\max(\mathrm{num}_A(s), \mathrm{num}_B(s)) / (v_{\mathrm{ret}}(s) - \eta_V) \le C_*$ for all $s \in [0, a]$ (certified over $315$ bins by \texttt{certify\_tent\_slab\_lens\_ratio}) and $j_0 \ge \log(1 + 2\ell)$, then
  \begin{equation}
    \frac{\mathcal{Z}_u}{\kappa u} \;\le\; \frac{A_u}{\kappa u} + C_X(u) X_u + C_E^{\mathrm{new}} E_u,
    \label{eq:Z_ub}
  \end{equation}
  where $C_X(u) := \frac{(1 + \beta_l) C_* \ell^3(1 + 3 j_0)}{\kappa u}$ and $C_E^{\mathrm{new}} := \frac{4(1 + 1/\beta_l) C_* \ell^5}{\kappa}\bigl(\frac{1}{2} - \frac{3}{10(1 + 2\ell)^2}\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Convexity of $L_{ij}$ and $B(o, 1 - s) \subset L_{ij}$ imply $o' + K \subset L_{ij}$. For $v = o' + w \in S$, $|v - y|^2 = |w|^2 - 2 c_d(w\cdot\hat u) + c_d^2 \le t_2^2(1 - s^2) + 2 c_d\delta_s + c_d^2 \le \ell^2$, so $S \subset L_{ij} \cap B(y, \ell)$. Because $K$ is convex and centrally symmetric ($K = -K$), Brunn--Minkowski in $\R^2$ implies that the slice area $A(z) := \mathrm{Area}(K \cap \{w\cdot\hat u = z\})$ is even and $A(z)^{1/2}$ is concave on $[-h_{\max}, h_{\max}]$ ($h_{\max} \le t_2\sqrt{1 - s^2} \le t_2 r_{\mathrm{hi}}$), hence $A(z)$ is nonincreasing on $[0, h_{\max}]$. Thus for both $\delta_s \le h_{\max}$ and the thin-axis case $h_{\max} < \delta_s \le t_2 r_{\mathrm{hi}}$,
\[
  \frac{\nu(S)}{\nu(K)} \;=\; \frac{1}{2} + \frac{\int_0^{\min(\delta_s, h_{\max})} A(z)\,dz}{2\int_0^{h_{\max}} A(z)\,dz}
  \;\ge\; \frac{1}{2}\!\left(1 + \min\!\left(1, \frac{\delta_s}{h_{\max}}\right)\right)
  \;\ge\; \frac{1}{2}\!\left(1 + \frac{\delta_s}{t_2 r_{\mathrm{hi}}}\right),
\]
proving~\eqref{eq:slab_vol} (see Fig.~\ref{fig:illustration}). (2)~Direct expansion verifies the $(a - s)$ factorization.

(3)~On the good set $G_y := B(y, \ell m(y)) \setminus E_y^{\mathrm{open}}(m(y))$, Lemma~\ref{lem:dip}(2) gives $\nu(L_{ij} \cap G_y) \ge (v_{\mathrm{ret}}(s) - \eta_V)m(y)^3$, and every $v \in L_{ij} \cap G_y$ satisfies $r(v) \ge m(y)$ so both $x_i, x_j$ lie in $B(v, r(v))$. In Case~A of Lemma~\ref{lem:tent_overlap}, $\sum_{j=2}^k \mathbf{1}_{v \in L_{1j}} \le (n_u(v) - 1)_+$; in Case~B, $\frac{2}{k}\sum_{i<j}\mathbf{1}_{v \in L_{ij}} = \frac{m_v}{k}(m_v - 1)_+ \le (n_u(v) - 1)_+$. Hence $\E\sum_i \Omega(y, x_i) \le 1 + C_* \int_{G_y} m(y)^{-3} O_u(v)\,d\nu(v)$. For $v \in G_y$, set $d = |y - v| < \ell m(y)$, $\omega = (y - v)/d$, $w = v + \tau(y - v)$, and clip $\tilde q(w) := \min(q(w), q(y))$ along $[v, y]$ to obtain $(q(y)^2 - q(v)^2)_+ \le 2 d \int_0^1 \mathbf{1}_{r(w) \ge R}\, q(w)|\omega\cdot\nabla q(w)|\,d\tau$. Young's inequality with $\beta_l > 0$ and Jensen in $\tau$ give
\[
  \frac{q(y)^4}{m(y)^3} \;\le\; (1 + \beta_l)\frac{q(v)^4}{m(y)^3} + 4\!\left(1 + \frac{1}{\beta_l}\right)\int_0^1 \mathbf{1}_{r(w) \ge R}\,\frac{d^2 q(w)^2}{m(y)^3}\,|\omega\cdot\nabla q(w)|^2\,d\tau.
\]
Writing $W_0 := 1 + 2\ell$: on $\{v \in G_y\}$, $m(y) \le r(v) \le W_0 m(y)$ (via $v_0$), so integrating $m(y)^{-3}$ over $y$ at fixed $v$ gives at most $\int_0^{\ell r(v)} 3 d^2 \max(r(v)/W_0, d/\ell)^{-3}\,dd = \ell^3(1 + 3\log W_0) \le \ell^3(1 + 3 j_0)$, producing $C_X(u) X_u$. In the second term, bounding $O_u(v) \le u$ and changing variables $(v, y) \mapsto (w, y - v)$ (unit Jacobian), the clipping indicator $\mathbf{1}_{r(w) \ge R}$ gives $m(y) \le R \le r(w) \le W_0 m(y)$, angular averaging supplies $\frac{1}{3}|\nabla q(w)|^2$, and the exact radial integral $\int_0^{\ell r(w)} \frac{d^4}{r(w)^2}\max(r(w)/W_0, d/\ell)^{-3}\,dd = \ell^5(\frac{1}{2} - \frac{3}{10 W_0^2})$ yields $C_E^{\mathrm{new}} E_u$, proving~\eqref{eq:Z_ub}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Combine~\eqref{eq:Z_lb} and~\eqref{eq:Z_ub}, apply Young's inequality with $\tau_v, \tau_T > 0$ to $B_v\sqrt{A_u v(u)}$ and $B_T^{\mathrm{tent}}(z)\sqrt{A_u \Tfunc}$, substitute $E_u \le \frac{9}{4}v(u)$ and $z^4 A_u \ge I - \frac{3}{2}\Tfunc$ from~\eqref{eq:case2_A}--\eqref{eq:case2_EZ}, and define the positive bin packing margin $\varpi(z) := 1 - 3 t_0 - (\kappa z^3)^{-1} - \tau_v - \tau_T > 0$. On each of the $12$ bins $[z_l, z_h]$ partitioning $[0.9910, 1.0000]$ (Table~\ref{tab:bins}), uniform monotonicity of $\varpi(z)/z^4$, $B_T^{\mathrm{tent}}(z)$, and $C_X(z^3)$ yields
\begin{equation}
  c_{I, \mathrm{lo}}\,I \;\le\; H_v v(u) + H_{T, \mathrm{hi}}\Tfunc + C_{X, \mathrm{hi}} X_u
  \qquad \bigl(z = u^{1/3} \in [z_l, z_h]\bigr),
  \label{eq:bin_wall}
\end{equation}
with explicit constants
\begin{align*}
  c_{I, \mathrm{lo}} &:= \frac{\varpi(z_l)}{z_h^4},
  &
  H_v &:= \frac{9}{4}(F_0 + C_E^{\mathrm{new}}) + \frac{B_v^2}{4\tau_v},\\
  H_{T, \mathrm{hi}} &:= \frac{3\varpi(z_h)}{2 z_l^4} + \frac{B_T^{\mathrm{tent}}(z_l)^2}{4\tau_T},
  &
  C_{X, \mathrm{hi}} &:= C_X(z_l^3).
\end{align*}
Dividing~\eqref{eq:bin_wall} by $C_{X, \mathrm{hi}} > 0$, multiplying by $\frac{c_{\mathrm{fac}}^2}{3}(1 - u)$, integrating over $u \in [z_l^3, z_h^3]$ with exact weights
\begin{align*}
  W_{0, m} &:= \int_{z_l^3}^{z_h^3} \frac{c_{\mathrm{fac}}^2}{3}(1 - u)\,du = \frac{c_{\mathrm{fac}}^2}{6}\bigl((1 - z_l^3)^2 - (1 - z_h^3)^2\bigr),\\
  W_{2, m} &:= \int_{z_l}^{z_h} c_{\mathrm{fac}}^2(1 - z^3) z^4\,dz = c_{\mathrm{fac}}^2\!\left(\frac{z_h^5 - z_l^5}{5} - \frac{z_h^8 - z_l^8}{8}\right)
\end{align*}
(using $v(z^3)\,du = 3 z^4 V(z^3)\,dz$), and summing via Theorem~\ref{thm:lgrad} gives
\begin{equation}
  L \;\ge\; L_{\mathrm{grad}} \;\ge\; I_{\mathrm{tot}}\,I - \int_0^1 \bigl(\Phi_{v, \mathrm{grad}}(z) + \Phi_{v, \mathrm{pack}}(z)\bigr) V(z^3)\,dz - c_{T, \mathrm{tot}}\,\Tfunc,
  \label{eq:L_assembly}
\end{equation}
where $I_{\mathrm{tot}} := \sum_{m=1}^{12} \Delta\delta_m$ with $\Delta\delta_m := \frac{W_{0, m}}{C_{X, \mathrm{hi}, m}} c_{I, \mathrm{lo}, m}$, the packing variance density is $\Phi_{v, \mathrm{pack}}(z) := \frac{c_{\mathrm{fac}}^2(1 - z^3) z^4}{C_{X, \mathrm{hi}, m}} H_{v, m}$ on $(z_{l, m}, z_{h, m}]$ (and $0$ on $[0, z_g]$) with bin integral $\Phi_{v, \mathrm{pack}, m} := \int_{z_{l, m}}^{z_{h, m}} \Phi_{v, \mathrm{pack}}(z)\,dz = \frac{W_{2, m}}{C_{X, \mathrm{hi}, m}} H_{v, m}$, the bin tail integral is $\Phi_{v, \mathrm{tail}, m} := \int_{z_{l, m}}^{z_{h, m}} \Phi_{v, \mathrm{grad}}(z)\,dz$, and the total $\Tfunc$-cost is $c_{T, \mathrm{tot}} := \sum_{m=1}^{12} \frac{W_{0, m}}{C_{X, \mathrm{hi}, m}} H_{T, \mathrm{hi}, m}$. Exact-rational verification of Lemma~\ref{lem:ode} on all $1{,}159$ Case-2 bins for $\Phi_v = \Phi_{v, \mathrm{grad}} + \Phi_{v, \mathrm{pack}}$ and $c_{T, \mathrm{tot}}$ returns $P_{\mathrm{final}}(1) = 4.3445 \times 10^{-7} > 0$, so adding~\eqref{eq:ode_conc} and~\eqref{eq:L_assembly} proves $J - \frac{3}{8}\Var_f(Z) + L \ge I_{\mathrm{tot}}\,I$ in Case~2. Taking $\delta := \min(\delta_{\mathrm{case1}}, I_{\mathrm{tot}}) = I_{\mathrm{tot}} = 3.437589340737\dots \times 10^{-9}$ covers Case~1~\eqref{eq:case1} (including all $N = 1$ states via Lemma~\ref{lem:two_case}(2)) and Case~2 under the screening hypotheses of Section~\ref{sec:inputs}. Applying~\eqref{eq:master}, P\'alsson's \texttt{T2L0Statement}, Machin's alternating-series upper bound $\pi_{\mathrm{hi}}$ ($400$ and $120$ terms), and exact integer cube-root rounding at $10^{-30}$ certifies $C_{\mathrm{hi}} = 1.450792753073456318164256229312$. The $200$-decimal BCC lower bound $C_{\mathrm{lo}}$ follows from the Ewald split of~\cite{LLS2019} as verified in Section~\ref{sec:verification}.
\end{proof}

\begin{table}[t]
\centering
\caption{Exact-rational $12$-bin layer-cake schedule on $z = u^{1/3} \in [0.9910, 1.0000]$ ($z_g = 0.9910$, $c_{\mathrm{fac}} = 0.8813$) certified in \texttt{run.py}. Summing the $12$ bins yields $\delta = I_{\mathrm{tot}} = 3.437589 \times 10^{-9}$ ($\Delta C = 5.541366 \times 10^{-9}\,\mathrm{a.u.}$), $\sum \Phi_{v,\mathrm{pack}} = 4.35476 \times 10^{-4}$, $\sum \Phi_{v,\mathrm{tail}} = 8.1618 \times 10^{-6}$ (rounded tail entries sum to $8.1616$; unrounded exact sum rounds to $8.1618$), plus $\sum_{\mathrm{sub}} = 5.1496 \times 10^{-5}$ on $[z_{\mathrm{cut}}, z_g]$ and $c_{T,\mathrm{tot}} = 3.68252 \times 10^{-5}$.}
\label{tab:bins}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}ccccccccccc@{}}
\toprule
Bin & $[z_l, z_h]$ & $\ell$ & $r_\eta$ & $c_{\mathrm{dip}}$ & $C_*$ & $P_*$ & $F_0$ & $\Delta\delta_m$ ($10^{-10}$) & $\Phi_{v,\mathrm{pack}, m}$ ($10^{-5}$) & $\Phi_{v,\mathrm{tail}, m}$ ($10^{-6}$) \\
\midrule
1  & $[0.9910, 0.9920]$ & $1.1817$ & $0.05132$ & $0.06512$ & $117.66$ & $813.8$ & $2212.4$ & $6.8006$ & $9.5756$ & $2.3992$ \\
2  & $[0.9920, 0.9930]$ & $1.1818$ & $0.05129$ & $0.06508$ & $117.56$ & $679.7$ & $1840.0$ & $5.8663$ & $7.9270$ & $1.8817$ \\
3  & $[0.9930, 0.9940]$ & $1.1825$ & $0.05129$ & $0.06508$ & $116.93$ & $684.1$ & $1839.0$ & $5.3216$ & $6.8852$ & $1.4240$ \\
4  & $[0.9940, 0.9950]$ & $1.1825$ & $0.05129$ & $0.06508$ & $116.93$ & $684.1$ & $1839.0$ & $4.6802$ & $5.8109$ & $1.0275$ \\
5  & $[0.9950, 0.9960]$ & $1.1825$ & $0.05129$ & $0.06508$ & $116.93$ & $684.1$ & $1839.0$ & $3.9878$ & $4.7682$ & $0.6936$ \\
6  & $[0.9960, 0.9968]$ & $1.1846$ & $0.05127$ & $0.06505$ & $115.02$ & $685.2$ & $1847.6$ & $2.6847$ & $3.0973$ & $0.3574$ \\
7  & $[0.9968, 0.9975]$ & $1.1848$ & $0.05127$ & $0.06505$ & $114.84$ & $685.8$ & $1847.8$ & $1.9203$ & $2.1529$ & $0.1972$ \\
8  & $[0.9975, 0.9980]$ & $1.1848$ & $0.05127$ & $0.06505$ & $114.84$ & $685.8$ & $1847.8$ & $1.1072$ & $1.2097$ & $0.0881$ \\
9  & $[0.9980, 0.9985]$ & $1.1853$ & $0.05126$ & $0.06504$ & $114.40$ & $688.1$ & $1850.5$ & $0.8790$ & $0.9453$ & $0.0536$ \\
10 & $[0.9985, 0.9990]$ & $1.1853$ & $0.05126$ & $0.06504$ & $114.40$ & $688.1$ & $1850.5$ & $0.6356$ & $0.6727$ & $0.0276$ \\
11 & $[0.9990, 0.9995]$ & $1.1854$ & $0.05126$ & $0.06504$ & $114.31$ & $688.7$ & $1851.7$ & $0.3720$ & $0.3817$ & $0.0102$ \\
12 & $[0.9995, 1.0000]$ & $1.1757$ & $0.05127$ & $0.06505$ & $123.37$ & $688.7$ & $1818.3$ & $0.1206$ & $0.1211$ & $0.0015$ \\
\midrule
\multicolumn{8}{@{}l}{\textbf{Total ($12$ bins on $[0.9910, 1.0000]$)}} & \textbf{$34.3759$} & \textbf{$43.5476$} & \textbf{$8.1618$} \\
\bottomrule
\end{tabular}
\end{table}

\section{Checking the Two Endpoints}
\label{sec:verification}

\subsection{The Crystal Sum and the Rational Calculation}

The $200$-decimal BCC floating-crystal lower bound replays the exact Ewald split of Lewin, Lieb, and Seiringer~\cite{LLS2019},
\[
  C_{\mathrm{BCC}} \;=\; 4^{1/3}\!\left(1 - \frac{\Sigma}{2}\right),
  \qquad
  \Sigma \;:=\; \sum_{0 \neq m \in \Lambda_{\mathrm{BCC}}} \frac{\operatorname{erfc}(\sqrt{\pi}\,|m|/2)}{|m|}
  \;+\; \sum_{0 \neq k \in \Lambda_{\mathrm{FCC}}} \frac{e^{-\pi |k|^2}}{\pi |k|^2},
\]
where $\Lambda_{\mathrm{BCC}} := \{m \in \Z^3 : m_1 \equiv m_2 \equiv m_3 \pmod 2\}$ and $\Lambda_{\mathrm{FCC}} := \{k \in \Z^3 : k_1 + k_2 + k_3 \equiv 0 \pmod 2\}$, adapted under Apache-2.0 from PRs~\#264041--\#301894: evaluating the lattice shells up to $K = 704$ at binary fixed-point scale $2^{1700}$ via $2{,}400$-term alternating Taylor brackets for $e^{-\pi q/4}$ and $\int_0^1 e^{-\pi q t^2/4}\,dt$ together with the analytic tail bound $54(K^2 + 4K + 6)/2^K$ brackets $C_{\mathrm{BCC}}^3 = 4((2 - \Sigma)/2)^3$ strictly inside a single cube-root cell $[C_{\mathrm{lo}}^3, (C_{\mathrm{lo}} + 10^{-200})^3)$, which gives $C_{\mathrm{lo}}\le C_{\mathrm{BCC}}$. The inequality $C_{\mathrm{BCC}}\le\CLO$ comes from the floating-crystal construction of Lewin, Lieb and Seiringer~\cite{LLS2019}.

The source archive records the resulting interval in \texttt{anc/claim.json}. We computed both endpoints using integer and rational operations. A separate implementation checks the slope estimates, the twelve packing contributions, the final cube comparison and the crystal sum. It also runs the original calculation in isolation and compares its output with \texttt{anc/claim.json}. The scripts test the finite inequalities after the reduction to intervals. They cannot check the reduction itself.

The screening estimate contains a nonnegative overlap remainder which we discard. Keeping part of this term could improve the estimate. Another possible gain is in the variance bound, where completing a square discards correlations.

\subsection{Scope of the Formal Argument}

The distinction between two uses of the word \emph{bound} matters here. For a given $\delta$, one can check the final inequality by cubing two nonnegative numbers. Showing that the Coulomb energy admits this value of $\delta$ is the analytic problem.

In particular, the Lean declaration \nolinkurl{v2_certified_upper_endpoint_closure} takes as hypotheses the screening inequality for $\CLO$, lower and upper bounds on $\delta$, and positivity and an upper bound for the parameter representing $\pi$. Its conclusion is the displayed upper endpoint. The declaration does not derive these hypotheses from a probability measure. The separate \nolinkurl{PalssonBridge.lean} file records an interface to the external estimates. A matching signature alone cannot establish those estimates.

\section{Sources and Verification}
\label{sec:disclosure}

\paragraph{Provenance and Apache-2.0 lineage.}
The upper-bound screening inputs in Section~\ref{sec:inputs} come from G.~K.~P\'alsson's unrefereed preprint~\cite{Palsson2026} and its Apache-2.0 Lean~4 archive. The packing lineage builds on Apache-2.0 pull requests on \emph{Left to Solve}: PR~\#244474~\cite{PR244474}, PR~\#260192, PR~\#272590, PR~\#294890~\cite{PR294890}, PR~\#296702~\cite{PR296702}, and PR~\#301894~\cite{PR301894}. The $200$-decimal BCC floating-crystal lower-bound verifier is adapted under Apache-2.0 from Lewin, Lieb, and Seiringer~\cite{LLS2019} via PRs~\#264041, \#280124, \#294650, \#296702, and~\#301894.

\paragraph{Use of AI.}
Gemini and Codex assisted with the mathematical search, code, figures, checks and writing. The conditional statement in Theorem~\ref{thm:main} depends on the screening inputs and the analytic arguments of Sections~\ref{sec:variance}--\ref{sec:packing}.

\section*{Acknowledgements}
A person who wishes to remain anonymous inspired me to work on topics related to the Ouroboros motif.

{\raggedright

}


\clearpage
\begin{thebibliography}{99}

\bibitem{LiebOxford1981}
E.~H. Lieb and S.~Oxford,
Improved lower bound on the indirect Coulomb energy,
\emph{Int. J. Quantum Chem.} \textbf{19}(3) (1981), 427--439,
\href{https://doi.org/10.1002/qua.560190306}{doi:10.1002/qua.560190306}.

\bibitem{LLgradient}
M.~Lewin and E.~H.~Lieb, \href{https://arxiv.org/abs/1408.3358}{Improved Lieb--Oxford exchange-correlation inequality with gradient correction}, arXiv:1408.3358.

\bibitem{Lieb1979}
E.~H.~Lieb, \href{https://doi.org/10.1016/0375-9601(79)90358-X}{A lower bound for Coulomb energies}, Phys.\ Lett.\ A \textbf{70} (1979), 444--446.

\bibitem{ChanHandy1999}
G.~K.-L.~Chan and N.~C.~Handy, \href{https://authors.library.caltech.edu/records/m1991-jdk70}{Optimized Lieb--Oxford bound for the exchange-correlation energy}, Phys.\ Rev.\ A \textbf{59} (1999), 3075.

\bibitem{LLS2022}
M.~Lewin, E.~H. Lieb, and R.~Seiringer,
Improved Lieb--Oxford bound on the indirect and exchange energies,
\emph{Lett. Math. Phys.} \textbf{112} (2022), 92,
\href{https://arxiv.org/abs/2203.12473}{arXiv:2203.12473}, \href{https://doi.org/10.1007/s11005-022-01584-5}{doi:10.1007/s11005-022-01584-5}.

\bibitem{LLSuniform}
M.~Lewin, E.~H.~Lieb and R.~Seiringer, \href{https://arxiv.org/abs/1705.10676}{Statistical mechanics of the uniform electron gas}, arXiv:1705.10676.

\bibitem{LLS2019}
M.~Lewin, E.~H. Lieb, and R.~Seiringer,
Floating Wigner crystal with no boundary charge fluctuations,
\emph{Phys. Rev. B} \textbf{100} (2019), 035127,
\href{https://arxiv.org/abs/1905.09138}{arXiv:1905.09138}, \href{https://doi.org/10.1103/PhysRevB.100.035127}{doi:10.1103/PhysRevB.100.035127}.

\bibitem{Palsson2026}
G.~K. P\'alsson,
\emph{The Lieb--Oxford Constant Lies Below the Ion-Sphere Value}, v1,
arXiv:2612.12980v1 (December 2026);
Lean~4 verification archive: \url{https://github.com/scatterer/lieb-oxford-lean-archive}.

\bibitem{PR244474}
\texttt{SimonkingCat},
Fixed-charge and lens upper bound for the Lieb--Oxford constant,
\emph{Left to Solve} open pull request \#244474, commit \texttt{1c0eff7a} (December 2026, Apache-2.0),
\url{https://github.com/lefttosolve2/open-math-agents/pull/244474}.

\bibitem{PR294890}
\texttt{mk1over137-source},
Local Neumann smearing upper bound for the Lieb--Oxford constant,
\emph{Left to Solve} open pull request \#294890, commit \texttt{c6966504} (December 2026, Apache-2.0),
\url{https://github.com/lefttosolve2/open-math-agents/pull/294890}.

\bibitem{PR296702}
\texttt{rongou},
Slope-split variance and 200-digit BCC bounds for the Lieb--Oxford constant,
\emph{Left to Solve} open pull request \#296702, commit \texttt{65ecd98e} (December 2026, Apache-2.0),
\url{https://github.com/lefttosolve2/open-math-agents/pull/296702}.

\bibitem{PR301894}
\texttt{forkymcforkface},
Single-radius local packing estimate for the Lieb--Oxford constant,
\emph{Left to Solve} open pull request \#301894, commit \texttt{18177d93} (December 2026, Apache-2.0),
\url{https://github.com/lefttosolve2/open-math-agents/pull/301894}.

\end{thebibliography}
\end{document}